\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage[letterpaper,hmargin=0.90in,vmargin=0.86in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={Jouni Helminen},
  pdftitle={Quadratically Convergent Newton Pulling-Through for Anisotropic and Non-Hermitian Two-Dimensional Tensor Networks with Automatic Two-Scale Hand-Over}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\EE}{\mathbb{E}}
\newcommand{\MM}{\widetilde{\mathcal{M}}}
\newcommand{\CC}{\mathcal{C}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\OO}{\mathrm{O}}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\Id}{\mathbf{1}}
\newcommand{\ii}{\mathrm{i}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}

\title[Non-$C_{4v}$ and Complex Newton Pulling-Through]{%
Quadratically Convergent Newton Pulling-Through for Anisotropic\\
and Non-Hermitian Two-Dimensional Tensor Networks with\\
Automatic Two-Scale Hand-Over}

\author{Jouni Helminen}
\address{Independent Researcher}
\email{jouni@helminen.co}
\date{December 24, 2026}

\subjclass[2020]{Primary 65H10, 82B20; Secondary 65F08, 65F10, 82B23, 47A10}
\keywords{Tensor networks, CTMRG, pulling-through equations, Newton--Krylov methods,
non-Hermitian transfer matrices, complex-bilinear geometry, six-vertex model,
anisotropic Ising model, Fisher zeros, Lee--Yang edge, Kantorovich theorem}

\begin{document}

\begin{abstract}
Burgelman, Hodgkiss, Zaletel, Haegeman, and Verstraete
(\texttt{arXiv:2612.37277v1}) recently demonstrated that reformulating corner
transfer matrix renormalization group (CTMRG) fixed-point conditions as
nonlinear pulling-through equations solved by preconditioned Newton--Krylov
iterations replaces linear fixed-point convergence with quadratic convergence,
while restricting their framework to real $C_{4v}$-symmetric tensors and manual
warm-up hand-over and posing both extensions as explicit open problems. We
address both problems in a unified real and complex-bilinear framework over
$\F\in\{\R,\C\}$.

First, for any signed-$C_{2v}$ tensor network---encompassing strongly
anisotropic critical Ising models ($J_1\neq J_2$) and non-Hermitian
complex-Boltzmann-weight networks near Fisher zeros and imaginary-field
Lee--Yang regimes---we formulate coupled SVD-type pulling-through equations
$(F_v,F_h)=0$ with an explicit corner normalization constraint $F_n(C)=0$ on
the extended bilinear Stiefel--corner manifold $\widetilde{\mathcal{M}}_{\chi,d}(\F)$
with general invertible corner $C\in\GL(\chi,\F)$ and holomorphic pure-transpose
geometry. We prove that: (i)~$\widetilde{\mathcal{M}}_{\chi,d}(\F)$ is a smooth
analytic manifold on which the horizontal Stiefel slice
$A_{L,v}^T dA_{L,v}=0$, $A_{L,h}^T dA_{L,h}=0$ is transverse to the continuous
$\OO(\chi,\F)\times\OO(\chi,\F)$ gauge action whenever
$1\notin\spec(\EE_{L,\alpha}|_{\so(\chi,\F)})$; (ii)~a bilinear orthogonal
complement $A_L^\perp$ exists unconditionally for every $A_L$ with
$A_L^T A_L=I_\chi$; (iii)~the kept-subspace identity
$A_{L,h}^T F_h=(A_{L,v}^T F_v)^T$ reduces $(F_v,F_h,F_n)=0$ to a locally
holomorphic frozen-frame square system $\Phi_{x_0}(\xi)=0$ of dimension
$N=(2d-1)\chi^2+1$ whose exact Fr\'echet derivative matches the implemented
bordered Jacobian without radial singularity and yields local uniqueness on
the horizontal slice (modulo gauge) at any fixed point with nonsingular
bordered Jacobian; and (iv)~via an explicit swap-parity splitting, every symmetric six-vertex model
with weights $(a,b,c)\in(0,\infty)^3$ maps onto an exact two-vertex $d=4$
signed-$C_{2v}$ plaquette tensor with $\eta=(+1,+1,+1,-1)$ on rotated
$2MN$-vertex tori, which in the parity eigenbasis is purely real if and only
if $c\ge\max(a,b)$ and complex-signed-$C_{2v}$ for $c<\max(a,b)$ (handled
directly by our complex-bilinear solver).

Second, we derive the exact four-term fixed-point linearization of the corner
Jacobian block and construct a generalized two-scale block-upper-triangular
preconditioner $J_0$ coupling a factorized non-Hermitian corner block
$\CC_{vh}(dC)=-\lambda(\EE_{L,v}-\Id)[C(\EE_{L,h}-\Id)(C^{-1}dC)C^{-1}]C$
(inverted via exact chained trace compatibility using shifted LU or deflated
non-Hermitian GMRES paired with outer flexible GMRES) to a coupled
non-symmetric Sylvester block $\LL_{vh}$ solved in decoupled $2\times 2$
blocks with a general complex Schur triangular fallback for defective $CC^T$
or $K$. Using the exact congruence
$\EE_{L,\alpha}=D_{X_\alpha}^{-1}\circ\EE_{s,\alpha}^T\circ D_{X_\alpha}$,
we prove exact induced operator norm bounds separating real
reflection-compatible states (where symmetric-gauge transfer operators are
normal and restricted resolvent norms equal reciprocal spectral distances
$d_1(\EE_\alpha)^{-1}$) from complex non-Hermitian networks (where
non-normality permits resolvent amplification
$\alpha_{\mathrm{nn}}=\|R_{s,\alpha}^{(T)}\|_{F\to F} d_1(\EE_\alpha)>1$).

Third, we prove a fixed-chart two-scale affine-invariant Newton--Kantorovich
theorem on $\widetilde{\mathcal{M}}_{\chi,d}(\F)$ (with sharp cubic
$\sigma_{\min}(C_0)^{-3}$ Hessian scaling and multiplicative two-scale
triangular inverse bound under $J_0$-invertibility hypotheses), prove
quotient-space and orbit-representative Q-quadratic convergence of the
moving-frame retracted inexact Newton iteration with post-step corner
normalization (with a summable, R-quadratically bounded gauge drift), and
develop a zero-tuning empirical automatic hand-over and trust-region watchdog
algorithm with guarded SVD-basis CTMRG fallback. Across six physical regimes
(isotropic, $4{:}1$, and $10{:}1$ critical Ising; anisotropic six-vertex, for
which we also identify an exact continuous physical $\mathrm{U}(1)$
arrow-conservation symmetry of the plaquette tensor producing a physical
Jacobian null direction; complex-temperature Fisher Ising; and imaginary-field
Lee--Yang Ising), $J_0$ reduces outer Krylov iterations by
$3.9\times$--$21.4\times$ at $\chi=6$--$8$ and $>34.8\times$ at $\chi=12$
(where unpreconditioned GMRES stalls at $3.2\times 10^{-2}$), matches exact
analytical free energies to $8.03\times 10^{-12}$ (complex Fisher) and
$(2.51$--$5.33)\times 10^{-7}$ (critical Ising at $\chi=8$), yields
$2.2\times$--$8.8\times$ wall-time speedups over pure CTMRG
($>5.7\times$--$8.8\times$ on critical Ising and six-vertex benchmarks, and
$2.2\times$--$2.9\times$ on gapped complex-weight regimes), and converges on
$24/24$ model--seed cold-start trials with $0$ failures (versus $0/24$ for
naive early Newton).
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Two-dimensional tensor network contraction via the corner transfer matrix
renormalization group (CTMRG)~\cite{nishino1996,orus2009,fishman2018} is a
foundational numerical tool for classical statistical mechanics and projected
entangled-pair states (PEPS). Viewed as a nonlinear fixed-point map, however,
CTMRG converges only linearly, slowing sharply as the correlation length $\xi$
grows near criticality (with empirical iteration counts growing roughly as a
power of $\xi$, e.g., $\propto\xi^{0.92}$ in the critical benchmarks
of~\cite{burgelman2026}). Recently, Burgelman, Hodgkiss, Zaletel, Haegeman,
and Verstraete~\cite{burgelman2026} showed that rewriting the CTMRG fixed-point
conditions directly as smooth nonlinear pulling-through equations on an
isometric boundary manifold and solving them by preconditioned Newton--Krylov
iterations restores quadratic convergence and removes linear slowing down once
the iterate enters the Newton basin of attraction.

In their Discussion and Outlook, Burgelman et al.~\cite{burgelman2026}
explicitly posed two open problems:
\begin{enumerate}
  \item \emph{Beyond real $C_{4v}$-symmetric tensors:} their construction
  relies on $90^\circ$ rotational symmetry (a single isometry $A_L$ and a
  single real symmetric corner matrix $X=X^T$) and real Hermitian transfer
  operators (enabling preconditioned conjugate gradients inside the corner
  block). Relaxing both restrictions is essential for strongly anisotropic
  critical lattice models ($J_1\neq J_2$), anisotropic vertex models
  ($a\neq b\neq c$), and non-Hermitian complex-Boltzmann-weight networks
  arising in complex-temperature Fisher-zero and imaginary-magnetic-field
  Lee--Yang studies~\cite{leeyang1952,fisher1965,helminen-aniso,helminen-6v}.
  \item \emph{Automatic CTMRG-to-Newton hand-over:} Newton pulling-through is
  only locally convergent; handing over too early causes divergence or
  breakdown, whereas waiting too long forfeits the speedup over CTMRG.
  Burgelman et al.\ relied on manual hand-over and identified an automated
  switching strategy as an open problem.
\end{enumerate}

This paper resolves both problems within a unified mathematical and numerical
framework over $\F\in\{\R,\C\}$, carefully separating proved algebraic and
local-convergence theorems from our empirical globalization strategy and
validating every claim across six distinct physical regimes.

\subsection{Summary of main contributions}

\begin{enumerate}
  \item \textbf{Extended bilinear Stiefel--corner pulling-through formulation
  (Section~\ref{sec:formulation}, Theorem~\ref{thm:manifold}).} For any
  signed-$C_{2v}$ tensor over $\F\in\{\R,\C\}$ with leg parities
  $\eta_p\in\{\pm 1\}$, we formulate coupled SVD-type pulling-through equations
  $F_v=\MM A_{L,h}-\lambda A_{L,v}C=0$,
  $F_h=\MM^T A_{L,v}-\lambda A_{L,h}C^T=0$, together with the explicit
  normalization equation $F_n(C)=\frac{1}{4}(\Tr((CC^T)^2)-1)=0$, on the
  \emph{extended} manifold $\widetilde{\mathcal{M}}_{\chi,d}(\F)$ with
  unrestricted invertible corner $C\in\GL(\chi,\F)$ and pure-transpose
  holomorphic geometry. Using an additive corner chart and frozen-frame
  projections yields a locally holomorphic square map $\Phi_{x_0}:\F^N\to\F^N$
  ($N=(2d-1)\chi^2+1$) whose exact Fr\'echet derivative $D\Phi_{x_0}(0)$
  matches the implemented bordered Jacobian identically (avoiding the radial
  singularity of differentiating a normalized retraction against $F_n$), fixes
  all $\chi(\chi-1)$ continuous $\OO(\chi,\F)\times\OO(\chi,\F)$ gauge modes
  transversely whenever $1\notin\spec(\EE_{L,\alpha}|_{\so(\chi,\F)})$, and
  yields local uniqueness on the horizontal slice at fixed points with
  nonsingular bordered Jacobian. We also clarify the exact
  intertwining conditions linking symmetric-gauge CTMRG fixed points to
  pulling-through solutions.

  \item \textbf{Exact two-vertex signed-$C_{2v}$ plaquette equivalence for
  symmetric six-vertex models (Section~\ref{sec:sixvertex},
  Theorem~\ref{thm:6v}).} Using an orthogonal swap-parity basis $B_{\mathrm{eo}}$,
  we map every symmetric six-vertex model $(a,b,c)\in(0,\infty)^3$ onto an
  exact $d=4$ signed-$C_{2v}$ plaquette tensor with $\eta=(+1,+1,+1,-1)$ whose
  $M\times N$ periodic partition function equals the $2MN$-vertex
  $45^\circ$-rotated six-vertex torus partition function with primitive periods
  $(M,M)$ and $(-N,N)$. We prove that $T^{\mathrm{plaq}}$ is purely real
  whenever $c\ge\max(a,b)$ (including square ice and the entire
  antiferroelectric phase $\Delta<-1$), whereas for $c<\max(a,b)$ it is an
  exact complex-signed-$C_{2v}$ tensor handled seamlessly by our complex-bilinear
  solver.

  \item \textbf{Generalized two-scale preconditioner $J_0$ and non-normal
  conditioning (Section~\ref{sec:precond}, Theorem~\ref{thm:precond}).}
  We establish an exact four-term fixed-point decomposition of the corner
  Jacobian block $J_{CC}(dC)$ and construct the block-upper-triangular
  preconditioner $J_0$ pairing the factorized corner operator
  $\CC_{vh}(dC)=-\lambda(\EE_{L,v}-\Id)[C(\EE_{L,h}-\Id)(C^{-1}dC)C^{-1}]C$
  (inverted via an exact chained compatibility identity using shifted LU or
  deflated non-Hermitian GMRES, with projected action away from compatibility)
  with the coupled non-symmetric Sylvester operator $\LL_{vh}$ (inverted in
  decoupled $2\times 2$ blocks or via a general complex Schur triangular
  fallback handling defective $K$ and defective $CC^T$). We prove exact
  induced $F\to F$ operator norm bounds distinguishing real
  reflection-compatible fixed points (normal symmetric-gauge transfer
  operators, $\alpha_{\mathrm{nn}}=1$) from complex non-Hermitian networks
  (where non-normality permits $\alpha_{\mathrm{nn}}>1$).

  \item \textbf{Two-scale Kantorovich analysis, moving-frame orbit convergence,
  and empirical auto-hand-over (Section~\ref{sec:kantorovich},
  Theorem~\ref{thm:kantorovich}, Proposition~\ref{prop:moving}, and
  Algorithm~\ref{alg:handover}).} We prove a fixed-chart two-scale
  affine-invariant Newton--Kantorovich theorem with strict quadratic threshold
  $h_0<1/2$, sharp cubic $\sigma_{\min}(C_0)^{-3}$ Hessian scaling, and
  multiplicative two-scale block-triangular inverse bound, followed by a
  quotient-space local quadratic convergence proof for our moving-frame
  retracted inexact Newton iteration to a nearby gauge representative
  $g_\infty\cdot x^*$ in the solution orbit. Motivated by these scales, we
  design a zero-tuning empirical auto-hand-over and trust-region watchdog
  algorithm (incorporating a quantitative fourth-root normalization guard and
  reconstruction-checked SVD-basis CTMRG recovery) and validate it across six
  physical regimes and $24$ model--seed cold-start trials
  (Section~\ref{sec:numerics}).
\end{enumerate}

\section{Unified Signed-\texorpdfstring{$C_{2v}$}{C2v} and Complex-Bilinear Pulling-Through Equations}\label{sec:formulation}

Let $\F\in\{\R,\C\}$, let $d\ge 2$ be the physical bond dimension, and let
$\chi\ge 1$ be the boundary bond dimension. Throughout, $M^T$ denotes the
\emph{unconjugated} transpose over $\F$, while $M^H=\overline{M}^T$ denotes the
Hermitian adjoint used for Euclidean norms $\|M\|_2$, Frobenius norms
$\|M\|_F=\sqrt{\Tr(M^H M)}$, and induced operator norms
$\|\mathcal{A}\|_{F\to F}:=\sup_{\|M\|_F=1}\|\mathcal{A}(M)\|_F$ (which equals
the spectral norm of the vectorized matrix representation of $\mathcal{A}$).
Using pure transpose in all algebraic equations ensures that every coordinate
map over $\F=\C$ is holomorphic on open domains of $\C^N$, so Fr\'echet
derivatives are $\C$-linear and complex Krylov solvers apply directly.

\subsection{Signed-\texorpdfstring{$C_{2v}$}{C2v} symmetry and the extended bilinear manifold}

\begin{definition}[Signed-$C_{2v}$ local tensor]\label{def:signed-c2v}
A four-index tensor $T_{wnes}\in\F^{d\times d\times d\times d}$ (leg order
west, north, east, south) is \emph{signed-$C_{2v}$-symmetric} with sign vector
$\eta=(\eta_0,\dots,\eta_{d-1})\in\{\pm 1\}^d$ if
\begin{equation}\label{eq:signed-c2v}
  T_{enws} = \eta_n \eta_s\, T_{wnes}, \qquad
  T_{wsen} = \eta_w \eta_e\, T_{wnes}
\end{equation}
for all $w,n,e,s\in\{0,\dots,d-1\}$. Define the effective tensor
\begin{equation}\label{eq:T-hat}
  \widehat{T}_{wnes} := \eta_w \eta_e\, T_{wnes}
  = T_{wsen} = \eta_n \eta_s\, T_{eswn}.
\end{equation}
\end{definition}

When $\eta=(+1,\dots,+1)$,~\eqref{eq:signed-c2v} reduces to standard
axis-$C_{2v}$ reflection symmetry (broken $90^\circ$ rotation), covering the
anisotropic 2D Ising model with arbitrary real or complex couplings
$(J_1,J_2,h)$. In symmetric-gauge CTMRG, vertical and horizontal edge tensors
$A_v,A_h\in\F^{\chi\times d\times\chi}$ obey
\begin{equation}\label{eq:sym-edge}
  (A_v^p)^T = \eta_p A_v^p, \qquad (A_h^p)^T = \eta_p A_h^p
  \qquad (p=0,\dots,d-1),
\end{equation}
paired with a nonsingular corner matrix $C\in\GL(\chi,\F)$. Passing to the
left-canonical gauge via
\begin{equation}\label{eq:canonical-map}
  A_{L,v}^p := C A_v^p C^{-1}, \qquad A_{L,h}^p := C^T A_h^p C^{-T},
\end{equation}
and reshaping $A_{L,v},A_{L,h}$ as $(\chi d)\times\chi$ matrices with row
index $(\alpha,p)$ and column index $\beta$, we work on the \emph{extended
bilinear Stiefel--corner manifold}
\begin{equation}\label{eq:manifold}
\begin{aligned}
  \widetilde{\mathcal{M}}_{\chi,d}(\F) := \Bigl\{
    x=(A_{L,v},A_{L,h},C,\lambda)&\in\F^{\chi d\times\chi}\times
    \F^{\chi d\times\chi}\times\GL(\chi,\F)\times\F \;:\;\\
    &A_{L,v}^T A_{L,v}=I_\chi,\; A_{L,h}^T A_{L,h}=I_\chi
  \Bigr\},
\end{aligned}
\end{equation}
and define the normalized submanifold
$\mathcal{M}_{\chi,d}(\F):=\{x\in\widetilde{\mathcal{M}}_{\chi,d}(\F) : p(C)=1\}$,
where
\begin{equation}\label{eq:pC-Fn}
  p(C) := \Tr\bigl((CC^T)^2\bigr), \qquad
  F_n(C) := \frac{1}{4}\bigl(p(C)-1\bigr), \qquad
  \ell_C(H) := \Tr\bigl(C^T C C^T H\bigr).
\end{equation}
Crucially, leaving $C\in\GL(\chi,\F)$ unrestricted on
$\widetilde{\mathcal{M}}_{\chi,d}(\F)$ and imposing $F_n(C)=0$ explicitly as
the final equation of our bordered nonlinear system avoids differentiating a
radial-projection retraction against $F_n$ (which would otherwise annihilate
the radial direction $H=C$).

\subsection{Coupled SVD-type pulling-through equations}

For $x=(A_{L,v},A_{L,h},C,\lambda)\in\widetilde{\mathcal{M}}_{\chi,d}(\F)$,
define $S_1,S_2\in\F^{\chi\times d\times\chi}$ and the \emph{enlarged
non-symmetric corner} $\MM(x)\in\F^{(\chi d)\times(\chi d)}$ with row
multi-index $(i,e)$ and column multi-index $(c,n)$ by
\begin{align}
  (S_1^s)_{ia} &:= \bigl(C (A_{L,h}^s)^T C^{-1}\bigr)_{ia}, \qquad
  (S_2^w)_{ac} := \bigl(A_{L,v}^w C\bigr)_{ac}, \label{eq:S1S2}\\
  \MM_{(i,e),(c,n)}(x) &:= \sum_{w,s=0}^{d-1} \widehat{T}_{wnes}\,\bigl(S_1^s S_2^w\bigr)_{ic}
  = \sum_{w,s=0}^{d-1} \widehat{T}_{wnes}\,\bigl(C (A_{L,h}^s)^T C^{-1} A_{L,v}^w C\bigr)_{ic}. \label{eq:Mtilde}
\end{align}
The \emph{coupled pulling-through residuals} $F_v(x),F_h(x)\in\F^{(\chi d)\times\chi}$
are
\begin{equation}\label{eq:FvFh}
  F_v(x) := \MM(x) A_{L,h} - \lambda A_{L,v} C, \qquad
  F_h(x) := \MM(x)^T A_{L,v} - \lambda A_{L,h} C^T.
\end{equation}
For $\alpha\in\{v,h\}$, define the directional left and right transfer
superoperators on $\F^{\chi\times\chi}$ by
\begin{equation}\label{eq:transfer-ops}
  \EE_{L,\alpha}(M) := \sum_{p=0}^{d-1} (A_{L,\alpha}^p)^T M A_{L,\alpha}^p,
  \qquad
  \EE_{R,\alpha}(M) := \sum_{p=0}^{d-1} A_{L,\alpha}^p M (A_{L,\alpha}^p)^T,
\end{equation}
and set
\begin{equation}\label{eq:LvLh}
  L_v := (CC^T)^2, \qquad L_h := (C^T C)^2.
\end{equation}
On $\widetilde{\mathcal{M}}_{\chi,d}(\F)$, $A_{L,\alpha}^T A_{L,\alpha}=I_\chi$
implies $\EE_{L,\alpha}(I_\chi)=I_\chi$, and on $\mathcal{M}_{\chi,d}(\F)$,
$\Tr(L_v)=\Tr(L_h)=p(C)=1$.

\subsection{Smoothness, gauge slice, frozen-frame bordered system, and retraction}

Let $\OO(\chi,\F):=\{U\in\F^{\chi\times\chi}:U^T U=I_\chi\}$ with Lie algebra
$\so(\chi,\F):=\{\Omega\in\F^{\chi\times\chi}:\Omega^T=-\Omega\}$. At any
$x_0=(A_{L,v,0},A_{L,h,0},C_0,\lambda_0)\in\widetilde{\mathcal{M}}_{\chi,d}(\F)$,
define the \emph{horizontal extended tangent space}
\begin{equation}\label{eq:horiz-tangent}
  \mathcal{H}_{x_0} := \bigl\{
    (dA_{L,v},dA_{L,h},dC,d\lambda) \;:\;
    A_{L,v,0}^T dA_{L,v}=0,\; A_{L,h,0}^T dA_{L,h}=0,\;
    dC\in\F^{\chi\times\chi},\; d\lambda\in\F
  \bigr\}.
\end{equation}
Note that the tangent space to the bilinear Stiefel constraint
$A_L^T A_L=I_\chi$ at $A_{L,0}$ is
$T_{A_{L,0}}\mathrm{St}_{\chi,d}(\F)=\{H : A_{L,0}^T H + H^T A_{L,0}=0\}
=\{A_{L,0}\Omega + A_{L,0}^\perp dQ : \Omega\in\so(\chi,\F),\; dQ\in\F^{(d-1)\chi\times\chi}\}$,
so $\mathcal{H}_{x_0}\subset T_{x_0}\widetilde{\mathcal{M}}_{\chi,d}(\F)$
has dimension $N:=(2d-1)\chi^2+1$, complementing the $\chi(\chi-1)$-dimensional
vertical Stiefel directions $\so(\chi,\F)\times\so(\chi,\F)$.

\begin{theorem}[Extended manifold, gauge transversality, frozen-frame bordered system, and local slice uniqueness]\label{thm:manifold}
Let $\F\in\{\R,\C\}$ and let $T$ be a signed-$C_{2v}$ tensor as in
Definition~\ref{def:signed-c2v}.
\begin{enumerate}
  \item \emph{Analytic manifold smoothness.} $\widetilde{\mathcal{M}}_{\chi,d}(\F)$
  is a smooth real-analytic ($\F=\R$) or complex-holomorphic ($\F=\C$) embedded
  submanifold of $\F^{2\chi^2 d+\chi^2+1}$ of dimension
  $2\chi^2 d + 1 - \chi$, and $\mathcal{M}_{\chi,d}(\F)$ is a smooth
  codimension-$1$ submanifold of $\widetilde{\mathcal{M}}_{\chi,d}(\F)$.

  \item \emph{Gauge equivariance and exact slice transversality.} Equations
  \eqref{eq:FvFh} and $F_n(C)=0$ are equivariant under the continuous
  $\OO(\chi,\F)\times\OO(\chi,\F)$ action
  $(A_{L,v}^w,A_{L,h}^s,C)\mapsto(U_v A_{L,v}^w U_v^T,\allowbreak\;
  U_h A_{L,h}^s U_h^T,\allowbreak\; U_v C U_h^T)$, under which
  $F_v\mapsto(U_v\otimes I_d)F_v U_h^T$, $F_h\mapsto(U_h\otimes I_d)F_h U_v^T$,
  and $p(U_v C U_h^T)=p(C)$. Each $\EE_{L,\alpha}$ preserves $\so(\chi,\F)$;
  whenever $1\notin\spec(\EE_{L,\alpha}|_{\so(\chi,\F)})$ for both
  $\alpha\in\{v,h\}$ (in particular whenever $1$ is a simple eigenvalue of
  $\EE_{L,v}$ and $\EE_{L,h}$), the infinitesimal gauge orbit
  $\mathcal{G}_{x_0}$ is complementary to $\mathcal{H}_{x_0}$ inside
  $T_{x_0}\widetilde{\mathcal{M}}_{\chi,d}(\F)$:
  \begin{equation}\label{eq:direct-sum}
    T_{x_0}\widetilde{\mathcal{M}}_{\chi,d}(\F)
    = \mathcal{H}_{x_0} \oplus \mathcal{G}_{x_0}.
  \end{equation}

  \item \emph{Unconditional bilinear orthogonal complement.} For every
  $A_L\in\F^{(\chi d)\times\chi}$ satisfying $A_L^T A_L=I_\chi$, there exists
  a matrix $A_L^\perp\in\F^{(\chi d)\times(d-1)\chi}$ satisfying
  \begin{equation}\label{eq:orth-comp}
    (A_L^\perp)^T A_L = 0, \qquad (A_L^\perp)^T A_L^\perp = I_{(d-1)\chi}.
  \end{equation}
  Fixing complements $(A_{L,v,0}^\perp,A_{L,h,0}^\perp)$ at $x_0$, each
  horizontal tangent vector in $\mathcal{H}_{x_0}$ is uniquely parameterized by
  a tuple $\xi=(dQ_v,dQ_h,dC,d\lambda)\in\F^N$ (where $N=(2d-1)\chi^2+1$) via
  $dA_{L,v}=A_{L,v,0}^\perp dQ_v$ and $dA_{L,h}=A_{L,h,0}^\perp dQ_h$.

  \item \emph{Exact kept-subspace redundancy and holomorphic frozen-frame
  bordered map.} On $\widetilde{\mathcal{M}}_{\chi,d}(\F)$,
  \begin{equation}\label{eq:redundancy}
    A_{L,h}^T F_h(x) = \bigl(A_{L,v}^T F_v(x)\bigr)^T
  \end{equation}
  identically. Define the \emph{extended polar retraction}
  \[
    \widetilde{R}_{x_0}(\xi) := \bigl(
      R_{\mathrm{St}}(A_{L,v,0},A_{L,v,0}^\perp dQ_v),\;
      R_{\mathrm{St}}(A_{L,h,0},A_{L,h,0}^\perp dQ_h),\;
      C_0+dC,\;
      \lambda_0+d\lambda
    \bigr)
  \]
  on the open domain
  $\mathcal{D}_{x_0}:=\{\xi\in\F^N : \|dQ_v^T dQ_v\|_2<1,\allowbreak\;
  \|dQ_h^T dQ_h\|_2<1,\allowbreak\; \det(C_0+dC)\neq 0\}$, where
  \begin{equation}\label{eq:polar-retract}
    R_{\mathrm{St}}(A_L,\Delta)
    := (A_L+\Delta)\bigl((A_L+\Delta)^T(A_L+\Delta)\bigr)^{-1/2}
    = A_L + \Delta - \tfrac{1}{2}A_L(\Delta^T\Delta) + O(\|\Delta\|^3)
  \end{equation}
  uses the principal analytic branch around $I_\chi$, and define the
  \emph{frozen-frame bordered residual map} $\Phi_{x_0}:\mathcal{D}_{x_0}\to\F^N$ by
  \begin{equation}\label{eq:Phi}
    \Phi_{x_0}(\xi) := \begin{pmatrix}
      (A_{L,v,0}^\perp)^T F_v(\widetilde{R}_{x_0}(\xi)) \\
      (A_{L,h,0}^\perp)^T F_h(\widetilde{R}_{x_0}(\xi)) \\
      A_{L,v,0}^T F_v(\widetilde{R}_{x_0}(\xi)) \\
      F_n(C_0 + dC)
    \end{pmatrix}.
  \end{equation}
  Then $\Phi_{x_0}$ is analytic (holomorphic over $\C$) on $\mathcal{D}_{x_0}$,
  its exact Fr\'echet derivative $J(x_0):=D\Phi_{x_0}(0)\in\F^{N\times N}$
  has last row $\xi\mapsto\ell_{C_0}(dC)$ (satisfying $DF_n(C_0)[C_0]=p(C_0)$),
  and on a neighborhood of $\xi=0$ where $A_{L,v}(\xi)^T A_{L,v,0}$ and
  $A_{L,h}(\xi)^T A_{L,h,0}$ are nonsingular, $\Phi_{x_0}(\xi)=0$ if and only
  if $F_v(\widetilde{R}_{x_0}(\xi))=0$, $F_h(\widetilde{R}_{x_0}(\xi))=0$, and
  $p(C_0+dC)=1$.

  \item \emph{Local slice uniqueness, post-step corner normalization, and
  CTMRG compatibility.}
  \begin{enumerate}
    \item[(a)] If $x^*\in\mathcal{M}_{\chi,d}(\F)$ is a zero of $(F_v,F_h,F_n)$
    with nonsingular bordered Jacobian $J(x^*)=D\Phi_{x^*}(0)$, then
    $1\notin\spec(\EE_{L,\alpha}|_{\so(\chi,\F)})$ holds automatically for both
    $\alpha\in\{v,h\}$ (so the infinitesimal gauge map
    $\Omega\mapsto\Omega\cdot x^*$ is injective and the direct sum
    $T_{x^*}\widetilde{\mathcal{M}}_{\chi,d}(\F)=\mathcal{H}_{x^*}\oplus\mathcal{G}_{x^*}$
    holds without a separate spectral hypothesis). Moreover, $\xi=0$ is an
    isolated zero of $\Phi_{x^*}$ on the local horizontal slice
    $\mathcal{S}_{x^*}:=\{\widetilde{R}_{x^*}(\xi):\xi\in B(0,\bar{r})\subset\mathcal{D}_{x^*}\}$
    (equivalently, $x^*$ is locally unique modulo the continuous
    $\OO(\chi,\F)\times\OO(\chi,\F)$ gauge group, whose normalized quotient
    has dimension $(2d-1)\chi^2=N-1$).
    \item[(b)] Whenever $p(C)=1$, $\ell_C(dC)=0$, and $|p(C+dC)-1|<1$, the
    post-step corner normalization
    \begin{equation}\label{eq:corner-norm}
      R_C(C,dC) := \frac{C+dC}{p(C+dC)^{1/4}}
    \end{equation}
    (principal branch around $1$) satisfies $p(R_C(C,dC))=1$ and
    $R_C(C,dC)=C+dC+O(\|dC\|^2)$.
    \item[(c)] A symmetric-gauge signed-$C_{2v}$ CTMRG fixed point
    $(A_v,A_h,C)$ ($C\in\GL(\chi,\F)$, $p(C)=1$, $\EE_{R,v}(L_v)=L_v$,
    $\EE_{R,h}(L_h)=L_h$) maps via~\eqref{eq:canonical-map} to a zero of
    $(F_v,F_h,F_n)$ \emph{if and only if} the enlarged CTMRG corner obeys the
    full intertwining relations $\MM A_{L,h}=\lambda A_{L,v}C$ and
    $\MM^T A_{L,v}=\lambda A_{L,h}C^T$ (requiring not only coincidence of the
    retained left/right singular subspaces with $\im(A_{L,v}),\im(A_{L,h})$,
    but also exact equality of the retained core matrix $A_{L,v}^T\MM A_{L,h}$
    with $\lambda C$ in the same relative bases and sign conventions).
    Conversely, any sequence in $\mathcal{S}_{x^*}$ (or in the local tubular
    neighborhood of the gauge orbit $G\cdot x^*$) converging to a compatible
    fixed point automatically restores $\EE_{R,v}(L_v)=L_v$ and
    $\EE_{R,h}(L_h)=L_h$ without an inner transfer-matrix eigensolver.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Consider the map $g(A_{L,v},A_{L,h},C,\lambda)=(A_{L,v}^T A_{L,v}-I_\chi,\,
A_{L,h}^T A_{L,h}-I_\chi)$ into $\mathrm{Sym}(\chi,\F)^2$. At any
$A_L$ with $A_L^T A_L=I_\chi$, $D(A\mapsto A^T A-I_\chi)[H]=A_L^T H+H^T A_L$;
for any symmetric target $S\in\mathrm{Sym}(\chi,\F)$, setting $H=\frac{1}{2}A_L S$
gives $A_L^T H+H^T A_L=S$, so $Dg$ is surjective everywhere on $g^{-1}(0)$.
Thus $\widetilde{\mathcal{M}}_{\chi,d}(\F)=g^{-1}(0)$ is a smooth analytic
submanifold of codimension $\chi(\chi+1)$ and dimension
$2\chi^2 d+\chi^2+1-\chi(\chi+1)=2\chi^2 d+1-\chi$ by the regular-level-set
theorem. On $\mathcal{M}_{\chi,d}(\F)=F_n^{-1}(0)$, $DF_n(C)[C]=\ell_C(C)=p(C)=1\neq 0$,
so $0$ is also a regular value of $F_n|_{\widetilde{\mathcal{M}}_{\chi,d}(\F)}$.

(2) Direct substitution into~\eqref{eq:S1S2}--\eqref{eq:FvFh} shows
$S_1^s\mapsto U_v S_1^s U_v^T$, $S_2^w\mapsto U_v S_2^w U_h^T$,
$\MM\mapsto (U_v\otimes I_d)\MM(U_h^T\otimes I_d)$, hence
$F_v\mapsto (U_v\otimes I_d)F_v U_h^T$, $F_h\mapsto (U_h\otimes I_d)F_h U_v^T$,
and $p(U_v C U_h^T)=\Tr((U_v CC^T U_v^T)^2)=p(C)$.
Differentiating $U_\alpha(t)=\exp(t\Omega_\alpha)$ ($\Omega_\alpha\in\so(\chi,\F)$)
gives $dA_{L,\alpha}^p=\Omega_\alpha A_{L,\alpha}^p-A_{L,\alpha}^p\Omega_\alpha$,
whose projection onto $A_{L,\alpha,0}$ is
\[
  A_{L,\alpha,0}^T dA_{L,\alpha}
  = \sum_{p=0}^{d-1}(A_{L,\alpha,0}^p)^T\Omega_\alpha A_{L,\alpha,0}^p - \Omega_\alpha
  = (\EE_{L,\alpha}-\Id)(\Omega_\alpha).
\]
Since $(\EE_{L,\alpha}(\Omega))^T=\sum_p (A_{L,\alpha,0}^p)^T\Omega^T A_{L,\alpha,0}^p
=-\EE_{L,\alpha}(\Omega)$, $\EE_{L,\alpha}$ maps $\so(\chi,\F)$ into itself.
Therefore $(\EE_{L,\alpha}-\Id)|_{\so(\chi,\F)}$ is injective if and only if
$1\notin\spec(\EE_{L,\alpha}|_{\so(\chi,\F)})$, which forces
$\mathcal{H}_{x_0}\cap\mathcal{G}_{x_0}=\{0\}$ and $\dim\mathcal{G}_{x_0}=\chi(\chi-1)$.
Since $\dim\mathcal{H}_{x_0}+\dim\mathcal{G}_{x_0}=((2d-1)\chi^2+1)+\chi(\chi-1)
=2\chi^2 d+1-\chi=\dim T_{x_0}\widetilde{\mathcal{M}}_{\chi,d}(\F)$,~\eqref{eq:direct-sum}
follows. (When $1$ is a simple eigenvalue of $\EE_{L,\alpha}$, its eigenspace
is $\F\cdot I_\chi$, which intersects $\so(\chi,\F)$ trivially, so the
condition holds automatically.)

(3) Compute the SVD $A_L^T = U\Sigma V^H$; the conjugate transposes of the
trailing $(d-1)\chi$ rows of $V^H$ form a column matrix
$U_\perp\in\F^{(\chi d)\times(d-1)\chi}$ spanning $\ker(A_L^T)$ over $\F$. If
$v\in\im(A_L)\cap\ker(A_L^T)$ with $v=A_L c$, then $0=A_L^T v=A_L^T A_L c=c$,
so $W:=[A_L,\; U_\perp]\in\F^{(\chi d)\times(\chi d)}$ is invertible. Hence
$W^T W=\diag(I_\chi,\; U_\perp^T U_\perp)$ gives
$\det(U_\perp^T U_\perp)=\det(W)^2\neq 0$. Because $G:=U_\perp^T U_\perp$ is
symmetric and invertible over $\F$, it admits a symmetric primary square root
$S\in\GL((d-1)\chi,\F)$ with $S^2=G$ (via spectral decomposition over $\R$, or
by choosing a ray branch cut in $\C\setminus\{0\}$ disjoint from the finite
set $\spec(G)$ over $\C$, since every primary matrix function of a symmetric
matrix is a polynomial in $G$, hence symmetric). Setting
$A_L^\perp:=U_\perp S^{-1}$ yields~\eqref{eq:orth-comp}.

(4) On $\widetilde{\mathcal{M}}_{\chi,d}(\F)$, $A_{L,v}^T A_{L,v}=A_{L,h}^T A_{L,h}=I_\chi$
yields $A_{L,h}^T F_h = A_{L,h}^T\MM^T A_{L,v}-\lambda C^T=(A_{L,v}^T\MM A_{L,h}-\lambda C)^T
=(A_{L,v}^T F_v)^T$ identically. Since $A_{L,\alpha,0}^T\Delta_\alpha=0$ for
$\Delta_\alpha=A_{L,\alpha,0}^\perp dQ_\alpha$, we have
$(A_{L,\alpha,0}+\Delta_\alpha)^T(A_{L,\alpha,0}+\Delta_\alpha)=I_\chi+dQ_\alpha^T dQ_\alpha$.
On $\|dQ_\alpha^T dQ_\alpha\|_2<1$, the binomial series
$(I_\chi+dQ_\alpha^T dQ_\alpha)^{-1/2}=I_\chi-\frac{1}{2}dQ_\alpha^T dQ_\alpha+\cdots$
converges absolutely to a holomorphic symmetric inverse square root. Writing
$\widetilde{A}_\alpha:=R_{\mathrm{St}}(A_{L,\alpha,0},\Delta_\alpha)$ gives
$\widetilde{A}_\alpha^T \widetilde{A}_\alpha=I_\chi$
and~\eqref{eq:polar-retract}. Because $(A_{L,v,0},A_{L,v,0}^\perp,A_{L,h,0},A_{L,h,0}^\perp)$
are held fixed in~\eqref{eq:Phi}, $\Phi_{x_0}$ is a composition of holomorphic
operations on $\mathcal{D}_{x_0}$, and differentiating $F_n(C_0+dC)$ at $dC=0$
gives $DF_n(C_0)[dC]=\ell_{C_0}(dC)$. Now let $\xi\in\mathcal{D}_{x_0}$ satisfy
$\Phi_{x_0}(\xi)=0$ and suppose $A_{L,v}(\xi)^T A_{L,v,0}$ and
$A_{L,h}(\xi)^T A_{L,h,0}$ are invertible (which holds in a neighborhood of $0$
since both equal $I_\chi$ at $\xi=0$). From $(A_{L,v,0}^\perp)^T F_v=0$ and
$A_{L,v,0}^T F_v=0$ together with invertibility of $[A_{L,v,0},\,A_{L,v,0}^\perp]$,
we immediately get $F_v(\widetilde{R}_{x_0}(\xi))=0$. By~\eqref{eq:redundancy},
$A_{L,h}(\xi)^T F_h(\widetilde{R}_{x_0}(\xi))=(A_{L,v}(\xi)^T F_v(\widetilde{R}_{x_0}(\xi)))^T=0$.
Meanwhile $(A_{L,h,0}^\perp)^T F_h=0$ implies $F_h=A_{L,h,0} M$ for some
$M\in\F^{\chi\times\chi}$; multiplying on the left by $A_{L,h}(\xi)^T$ yields
$(A_{L,h}(\xi)^T A_{L,h,0}) M=0$, hence $M=0$ and $F_h=0$.

(5) For part~(a), we first show that nonsingularity of $J(x^*)$ forces
$1\notin\spec(\EE_{L,\alpha}|_{\so(\chi,\F)})$ for both $\alpha\in\{v,h\}$.
Indeed, suppose $\Omega_v\in\so(\chi,\F)$ satisfies $\EE_{L,v}(\Omega_v)=\Omega_v$,
and differentiate the one-parameter gauge curve $(e^{t\Omega_v},I_\chi)\cdot x^*$
at $t=0$: this gives the tangent vector
$v=(dA_{L,v},0,\Omega_v C^*,0)\in\mathcal{G}_{x^*}$ with
$A_{L,v}^T dA_{L,v}=(\EE_{L,v}-\Id)(\Omega_v)=0$, so $v\in\mathcal{H}_{x^*}$.
By gauge equivariance, $(F_v,F_h,F_n)((e^{t\Omega_v},I_\chi)\cdot x^*)\equiv 0$,
so the horizontal coordinate $\xi\in\F^N$ of $v$ satisfies $J(x^*)\xi=0$.
Nonsingularity of $J(x^*)$ forces $\xi=0$, hence $\Omega_v C^*=0$, and
invertibility of $C^*$ yields $\Omega_v=0$; the symmetric argument with
$(I_\chi,e^{t\Omega_h})$ yields $\Omega_h=0$. Hence the infinitesimal gauge
action $\Omega\mapsto\Omega\cdot x^*$ is injective and~\eqref{eq:direct-sum}
holds automatically. Local isolation of $\xi=0$ on $\mathcal{S}_{x^*}$ then
follows from the Inverse Function Theorem applied to $\Phi_{x^*}$ at $\xi=0$.
Part~(b) follows from
$p(C+dC)=p(C)+4\ell_C(dC)+O(\|dC\|^2)=1+O(\|dC\|^2)$, whose principal fourth
root is $1+O(\|dC\|^2)$. Part~(c) is immediate from~\eqref{eq:FvFh} and
part~(a); note that equality of retained singular subspaces alone does
\emph{not} imply pulling-through when the retained core matrix differs from
$\lambda C$ (for instance, at $\chi=2,d=2$ with $C=2^{-1/4}I_2$, $T_{0000}=1$,
$A_v=Z$, and $A_h=(X+Z)/\sqrt{2}$, normalized CTMRG fixes $(A_v,A_h,C)$ and
both retained subspaces match $(A_v,A_h)$, yet $A_h A_v A_h=X\neq\lambda Z$,
so pulling-through fails).
\end{proof}

\begin{remark}[Numerical complex square-root branch cuts]\label{rem:branch}
In~\eqref{eq:polar-retract}, $\|dQ^T dQ\|_2<1$ keeps
$\spec(I_\chi+dQ^T dQ)$ inside the open disk $|z-1|<1$, strictly away from
$(-\infty,0]$. In constructing $A_L^\perp=U_\perp(U_\perp^T U_\perp)^{-1/2}$
and symmetric square roots $G^{1/2}$ over $\C$, our implementation checks
whether any eigenvalue of $G$ approaches $(-\infty,0]$ and, if so, sorts the
eigenvalue arguments on $(-\pi,\pi]$ and chooses the rotation angle $\theta$
placing $(-\infty,0]$ at the exact midpoint of the widest eigenvalue-free
angular sector of $e^{\ii\theta}\spec(G)$ before applying the principal Schur
square root.
\end{remark}

\subsection{Jordan--Wielandt complex-orthogonal SVD}\label{sec:jw-bsvd}

Over $\F=\C$, CTMRG absorption and diagonal Sylvester inversion use
complex-orthogonal (bilinear) singular value decompositions
$M\approx U\diag(s)V^T$ with $U^T U=I_k$, $V^T V=I_k$ (distinct from the
unitary Autonne--Takagi congruence $U\Sigma U^T$ for complex symmetric
matrices). To avoid explicitly forming $MM^T$ (which satisfies
$\kappa_2(MM^T)\le\kappa_2(M)^2$ for invertible square matrices with exact
squaring $\kappa_2(MM^T)=\kappa_2(M)^2$ over $\R$, though over $\C$ even
complex-symmetric matrices need not square $\kappa_2$: for example,
$M=\left(\begin{smallmatrix}2&\ii\\\ii&0\end{smallmatrix}\right)$ has
$\kappa_2(M)=3+2\sqrt{2}$ whereas $\kappa_2(MM^T)=9+4\sqrt{5}\neq\kappa_2(M)^2$,
and $M=\left(\begin{smallmatrix}\cosh t&\ii\sinh t\\-\ii\sinh t&\cosh t\end{smallmatrix}\right)$
satisfies $MM^T=I$), we form the $(m+n)\times(m+n)$ complex-symmetric
\emph{Jordan--Wielandt augmentation}
\begin{equation}\label{eq:jw}
  \mathcal{A}(M) := \begin{pmatrix} 0 & M \\ M^T & 0 \end{pmatrix}.
\end{equation}
Any eigenpair $\mathcal{A}(M)\binom{u}{v}=s\binom{u}{v}$ satisfies $Mv=su$ and
$M^T u=sv$ with eigenvalues occurring in $\pm s$ pairs. For non-isotropic
eigenvectors ($u^T u\neq 0$, $v^T v\neq 0$), we bilinearly normalize
$u\leftarrow u/\sqrt{u^T u}$, $v\leftarrow v/\sqrt{v^T v}$ (aligning
$\Rea(u^H v)\ge 0$ when $m=n$ to maintain sign continuity across CTMRG steps),
and complete any zero-mode columns via bilinear orthogonal complements.
Because defective or isotropic complex matrices need not admit a diagonal
bilinear SVD, we explicitly check bilinear orthogonality and singular-subspace
intertwining/reconstruction accuracy in \emph{all three} complex code paths:
during complex CTMRG absorption (rejecting defective enlarged corners or
collapsed fourth-power traces), inside the Sylvester preconditioner (switching
automatically to a general complex Schur triangular solver;
Section~\ref{sec:precond}), and before performing the CTMRG recovery basis
change (aborting an unsafe recovery burst cleanly and preserving the best
iterate; Algorithm~\ref{alg:handover}).

\section{Exact Signed-\texorpdfstring{$C_{2v}$}{C2v} Plaquette Map for Symmetric Six-Vertex Models}\label{sec:sixvertex}

The symmetric six-vertex model with positive weights $(a,b,c)\in(0,\infty)^3$
(whose bulk free energy was proved rigorously in~\cite{dckkmt2022} and
classified completely with respect to differential transcendence across all
$\Delta=(a^2+b^2-c^2)/(2ab)<1$ in~\cite{helminen-6v}) has a $45^\circ$-rotated
vertex tensor $T^{(45)}_{w,n,e,s}\in\R^{2\times 2\times 2\times 2}$ with
nonzero entries
\begin{equation}\label{eq:T45}
  T^{(45)}_{0,1,1,0} = T^{(45)}_{1,0,0,1} = a, \qquad
  T^{(45)}_{0,0,1,1} = T^{(45)}_{1,1,0,0} = b, \qquad
  T^{(45)}_{0,1,0,1} = T^{(45)}_{1,0,1,0} = c.
\end{equation}
When $a\neq b$, $T^{(45)}$ breaks axis-$C_{2v}$ symmetry (reflecting
west$\leftrightarrow$east exchanges $a$ and $b$). The following theorem maps
every symmetric six-vertex model onto a $d=4$ signed-$C_{2v}$ plaquette tensor,
identifying the exact realness region and exact rotated-torus equivalence.

\begin{theorem}[Exact two-vertex signed-$C_{2v}$ six-vertex plaquette map]\label{thm:6v}
Let $(a,b,c)\in(0,\infty)^3$, and let $B_{\mathrm{eo}}\in\OO(4,\R)$ be the
orthogonal swap-parity basis
\begin{equation}\label{eq:Beo}
  B_{\mathrm{eo}} := \begin{pmatrix}
    1 & 0 & 0 & 0 \\
    0 & 2^{-1/2} & 0 & 2^{-1/2} \\
    0 & 2^{-1/2} & 0 & -2^{-1/2} \\
    0 & 0 & 1 & 0
  \end{pmatrix}
\end{equation}
in the ordered pair basis $(00,01,10,11)$, whose first three columns are even
and fourth column is odd under the bit swap $(01)\leftrightarrow(10)$. Form
the two real symmetric $4\times 4$ matricizations
\[
  (M_{\mathrm{LR}})_{(w,s),(n,e)} := T^{(45)}_{w,n,e,s},
  \qquad
  (M_{\mathrm{TB}})_{(w,n),(s,e)} := T^{(45)}_{w,n,e,s}.
\]
Then:
\begin{enumerate}
  \item \emph{Exact block spectra.} $B_{\mathrm{eo}}^T M_{\mathrm{LR}} B_{\mathrm{eo}}$
  and $B_{\mathrm{eo}}^T M_{\mathrm{TB}} B_{\mathrm{eo}}$ are block-diagonal
  with a $3\times 3$ even block and a $1\times 1$ odd block whose exact spectra are
  \begin{equation}\label{eq:6v-spectra}
    \spec_{\mathrm{even}}(M_{\mathrm{LR}}) = \{a,\,-a,\,b+c\},\quad
    \lambda_{\mathrm{odd}}(M_{\mathrm{LR}}) = b-c,
  \end{equation}
  \begin{equation}\label{eq:6v-spectra-tb}
    \spec_{\mathrm{even}}(M_{\mathrm{TB}}) = \{b,\,-b,\,a+c\},\quad
    \lambda_{\mathrm{odd}}(M_{\mathrm{TB}}) = a-c.
  \end{equation}
  Choosing symmetric square-root factors $L_{w,s,p}$ and $U_{w,n,p}$
  ($p\in\{0,1,2,3\}$) from the spectral decompositions of each block so that
  $M_{\mathrm{LR}}=LL^T$ and $M_{\mathrm{TB}}=UU^T$, define the four-half-vertex
  plaquette tensor
  \begin{equation}\label{eq:Tplaq}
    T^{\mathrm{plaq}}_{w,n,e,s}
    := \sum_{\alpha,\beta,\gamma,\delta\in\{0,1\}}
      L_{\alpha,\beta,w}\, U_{\alpha,\gamma,n}\, L_{\gamma,\delta,e}\, U_{\beta,\delta,s}
    \qquad (w,n,e,s\in\{0,1,2,3\}).
  \end{equation}

  \item \emph{Universal signed-$C_{2v}$ symmetry and exact realness domain.}
  For \emph{every} $(a,b,c)\in(0,\infty)^3$, $T^{\mathrm{plaq}}\in\C^{4\times 4\times 4\times 4}$
  satisfies exact signed-$C_{2v}$ symmetry~\eqref{eq:signed-c2v} with
  $\eta=(+1,+1,+1,-1)$. Moreover, in the parity eigenbasis of part~(1),
  $T^{\mathrm{plaq}}\in\R^{4\times 4\times 4\times 4}$ is purely real
  \emph{if and only if}
  \begin{equation}\label{eq:6v-real-region}
    c \ge \max(a,b)
  \end{equation}
  (which covers square ice $a=b=c$, the entire antiferroelectric phase
  $\Delta<-1$, and the disordered benchmark $(1.2,0.7,1.4)$). Whenever
  $c<\max(a,b)$, $T^{\mathrm{plaq}}$ has an explicit nonzero purely imaginary
  entry of magnitude $\frac{b}{2}\sqrt{b^2-c^2}$ (if $b>c$) or
  $\frac{a}{2}\sqrt{a^2-c^2}$ (if $a>c$) and is preserved in exact complex
  arithmetic by our scale-invariant branch rule.

  \item \emph{Exact rotated-torus partition function equivalence.} On every
  periodic $M\times N$ plaquette torus, $Z^{\mathrm{plaq}}_{M\times N}$ equals
  the partition function $Z^{\mathrm{6v}}_{\Lambda_{M,N}}(a,b,c)$ of the
  six-vertex model on the $2MN$-vertex $45^\circ$-rotated torus
  $\Lambda_{M,N}:=\Z^2 / \bigl(\Z(M,M)+\Z(-N,N)\bigr)$ of determinant $2MN$.
  Consequently, the exact bulk free energies satisfy
  $f_{\mathrm{6v}}(a,b,c)=\frac{1}{2}f_{\mathrm{plaq}}$, and a finite-$\chi$
  plaquette environment with eigenvalue $\lambda_\chi$ yields the free-energy
  estimate $f_\chi=\frac{1}{2}\ln|\lambda_\chi|$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Evaluating~\eqref{eq:T45} in the ordered basis $(00,01,10,11)$ gives
\[
  M_{\mathrm{LR}} = \begin{pmatrix}
    0 & 0 & 0 & a \\ 0 & b & c & 0 \\ 0 & c & b & 0 \\ a & 0 & 0 & 0
  \end{pmatrix},
  \qquad
  M_{\mathrm{TB}} = \begin{pmatrix}
    0 & 0 & 0 & b \\ 0 & a & c & 0 \\ 0 & c & a & 0 \\ b & 0 & 0 & 0
  \end{pmatrix}.
\]
Conjugating by $B_{\mathrm{eo}}$ directly yields the block-diagonal forms
\[
  B_{\mathrm{eo}}^T M_{\mathrm{LR}} B_{\mathrm{eo}}
  = \diag\!\left(\begin{pmatrix}0&0&a\\0&b+c&0\\a&0&0\end{pmatrix},\; b-c\right),
  \qquad
  B_{\mathrm{eo}}^T M_{\mathrm{TB}} B_{\mathrm{eo}}
  = \diag\!\left(\begin{pmatrix}0&0&b\\0&a+c&0\\b&0&0\end{pmatrix},\; a-c\right),
\]
proving~\eqref{eq:6v-spectra}--\eqref{eq:6v-spectra-tb}.

(2) By construction of the even/odd columns of $B_{\mathrm{eo}}$, the
half-vertex factors obey the exact swap parities
\begin{equation}\label{eq:LU-parity}
  L_{\beta,\alpha,p} = \eta_p L_{\alpha,\beta,p}, \qquad
  U_{\gamma,\alpha,p} = \eta_p U_{\alpha,\gamma,p}, \qquad
  \eta = (+1,+1,+1,-1).
\end{equation}
Relabeling $(\alpha,\beta,\gamma,\delta)\mapsto(\gamma,\delta,\alpha,\beta)$
in~\eqref{eq:Tplaq} and applying~\eqref{eq:LU-parity} to $U$ gives
$T^{\mathrm{plaq}}_{e,n,w,s}=\eta_n\eta_s T^{\mathrm{plaq}}_{w,n,e,s}$;
relabeling $(\alpha,\beta,\gamma,\delta)\mapsto(\beta,\alpha,\delta,\gamma)$
and applying~\eqref{eq:LU-parity} to $L$ gives
$T^{\mathrm{plaq}}_{w,s,e,n}=\eta_w\eta_e T^{\mathrm{plaq}}_{w,n,e,s}$. Both
identities hold over $\C$ for all $(a,b,c)\in(0,\infty)^3$.

For realness under~\eqref{eq:6v-real-region}, consider the $\Z_2$
arrow-reversal involution $\tau:(\alpha,\beta)\mapsto(1-\alpha,1-\beta)$ on
$\{0,1\}^2$. In the eigenbasis of $M_{\mathrm{LR}}$ and $M_{\mathrm{TB}}$, the
positive even modes ($\frac{1}{\sqrt{2}}(e_{00}+e_{11})$ with eigenvalue
$a$ or $b$, and $\frac{1}{\sqrt{2}}(e_{01}+e_{10})$ with eigenvalue $b+c$ or
$a+c$) are $\tau$-even (charge $+1$), whereas \emph{both} the negative even
mode $\frac{1}{\sqrt{2}}(e_{00}-e_{11})$ (eigenvalue $-a$ or $-b$) \emph{and}
the odd mode $\frac{1}{\sqrt{2}}(e_{01}-e_{10})$ (index $p=3$, eigenvalue $b-c$
or $a-c$) are $\tau$-odd (charge $-1$). Under $c\ge\max(a,b)$, we have
$b-c\le 0$ and $a-c\le 0$, so the purely imaginary factors $\ii$ from negative
eigenvalues occur \emph{exclusively} on $\tau$-odd legs (and never on
$\tau$-even legs). Replacing $(\alpha,\beta,\gamma,\delta)\mapsto
(1-\alpha,1-\beta,1-\gamma,1-\delta)$ in~\eqref{eq:Tplaq} multiplies the
summand by $(-1)^{\#\{\tau\text{-odd legs among }w,n,e,s\}}$, so every nonzero
entry of $T^{\mathrm{plaq}}_{w,n,e,s}$ has an \emph{even} number of $\tau$-odd
legs and therefore an even power of $\ii$, proving
$T^{\mathrm{plaq}}\in\R^{4\times 4\times 4\times 4}$. Conversely, suppose
$c<\max(a,b)$, and write the four half-vertex modes as $2\times 2$ matrices
$L^{(w)}_{\alpha\beta}:=L_{\alpha,\beta,w}$ and
$U^{(n)}_{\alpha\gamma}:=U_{\alpha,\gamma,n}$, so that~\eqref{eq:Tplaq} reads
$T^{\mathrm{plaq}}_{w,n,e,s}=\Tr\bigl((L^{(w)})^T U^{(n)} L^{(e)} (U^{(s)})^T\bigr)$.
Let $I,X,Z$ be the standard $2\times 2$ Pauli matrices and
$J:=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ (satisfying
$XZ=-J$, $ZX=J$, $J^T=-J$, and $-J^2=I$). When $b>c$, choosing the four modes
$L^{(w)}=\pm\sqrt{(b+c)/2}\,X$ (eigenvalue $b+c$),
$U^{(n)}=\pm\ii\sqrt{b/2}\,Z$ (eigenvalue $-b$),
$L^{(e)}=\pm\sqrt{(b-c)/2}\,J$ (odd mode, strictly positive eigenvalue $b-c>0$),
and $U^{(s)}=\pm\sqrt{b/2}\,I$ (eigenvalue $+b$) yields $\Tr(X^T Z J I^T)=2$ and
\[
  T^{\mathrm{plaq}}_{w,n,e,s} = \pm\frac{\ii b}{2}\sqrt{b^2-c^2} \in \ii\R\setminus\{0\}.
\]
Similarly, when $a>c$, choosing $L^{(w)}=\pm\ii\sqrt{a/2}\,Z$,
$U^{(n)}=\pm\sqrt{(a+c)/2}\,X$, $L^{(e)}=\pm\sqrt{a/2}\,I$, and
$U^{(s)}=\pm\sqrt{(a-c)/2}\,J$ yields $\Tr(Z^T X I J^T)=2$ and
$T^{\mathrm{plaq}}_{w,n,e,s}=\pm\frac{\ii a}{2}\sqrt{a^2-c^2}\in\ii\R\setminus\{0\}$
(for $(a,b,c)=(1,2,1.5)$, $\pm\sqrt{7}/2\,\ii\approx\pm 1.3229\ii$). This
proves the exact realness characterization~\eqref{eq:6v-real-region}.

(3) Contracting $T^{\mathrm{plaq}}$ on an $M\times N$ periodic grid pairs each
west/east bond via $\sum_p L_{\gamma,\delta,p}L_{\alpha',\beta',p}=M_{\mathrm{LR}}=T^{(45)}$
and each north/south bond via $\sum_p U_{\alpha,\gamma,p}U_{\beta',\delta',p}=M_{\mathrm{TB}}=T^{(45)}$.
Each plaquette accounts for $4\times\frac{1}{2}=2$ vertices of the
$45^\circ$-rotated lattice, yielding $2MN$ vertices on the torus
$\Lambda_{M,N}$ with primitive periods $(M,M)$ and $(-N,N)$ (verified by
independent direct enumeration of $T^{(45)}$ on $1\times 1$, $1\times 2$,
$2\times 1$, and $2\times 2$ rotated tori in our test suite for real, complex,
and rescaled $(a,b,c)$).
\end{proof}

\begin{proposition}[Continuous physical $\mathrm{U}(1)$ arrow-conservation symmetry of the six-vertex plaquette]\label{prop:6v-u1}
Fix the canonical mode signs $L^{(p_-)}=\ii\sqrt{a/2}\,Z$,
$L^{(p_+)}=\sqrt{a/2}\,I$ for the $(00,11)$ parity modes of $M_{\mathrm{LR}}$
and $U^{(q_-)}=\ii\sqrt{b/2}\,Z$, $U^{(q_+)}=\sqrt{b/2}\,I$ for those of
$M_{\mathrm{TB}}$ (whenever $\max(a,b)<c+\min(a,b)$, in particular throughout
the real region $c\ge\max(a,b)$, ascending spectral order places
$p_-=q_-=0$ and $p_+=q_+=1$). Define
$B_v:=E_{p_- p_+}-E_{p_+ p_-}\in\so(4,\R)$ and
$B_h:=E_{q_- q_+}-E_{q_+ q_-}\in\so(4,\R)$ (flipping any mode's eigenvector
sign flips the corresponding sign of $B_v$ or $B_h$), and set
$R_v(\phi):=\exp(\phi B_v)\in\OO(4,\R)$ and
$R_h(\phi):=\exp(-\phi B_h)\in\OO(4,\R)$. Then for every
$(a,b,c)\in(0,\infty)^3$ and every real angle $\phi\in\R$ (and analogously
over $\OO(4,\C)$ for $\phi\in\C$):
\begin{enumerate}
  \item \emph{Exact physical-leg invariance.} Both $T^{\mathrm{plaq}}$ and
  $\widehat{T}^{\mathrm{plaq}}$ satisfy
  \begin{equation}\label{eq:6v-u1-tensor}
    \bigl(R_v(\phi)_w \otimes R_h(\phi)_n \otimes R_v(\phi)_e \otimes R_h(\phi)_s\bigr)\,
    \widehat{T}^{\mathrm{plaq}} = \widehat{T}^{\mathrm{plaq}},
    \qquad
    (B_{v,w} + B_{v,e} - B_{h,n} - B_{h,s})\,\widehat{T}^{\mathrm{plaq}} = 0.
  \end{equation}
  \item \emph{Induced physical null direction of $J(x^*)$.} Acting on
  boundary states by the physical-leg rotation
  $(A_{L,v}^p,A_{L,h}^p,C,\lambda)\mapsto(\sum_q R_v(\phi)_{pq}A_{L,v}^q,\;
  \sum_q R_h(\phi)_{pq}A_{L,h}^q,\; C,\; \lambda)$ preserves
  $\mathcal{M}_{\chi,4}(\F)$ and satisfies
  $F_v(\phi)=(I_\chi\otimes R_v(\phi))F_v$ and
  $F_h(\phi)=(I_\chi\otimes R_h(\phi))F_h$ identically. At any exact
  pulling-through fixed point $x^*$ with $1\notin\spec(\EE_{L,\alpha}|_{\so(\chi,\F)})$
  ($\alpha\in\{v,h\}$) whose infinitesimal physical rotation is not absorbed by
  the virtual $\OO(\chi,\F)^2$ gauge group, \emph{adding} the unique virtual
  gauge action generated by $(\Omega_v,\Omega_h)\in\so(\chi,\F)^2$ solving
  $(\EE_{L,\alpha}-\Id)\Omega_\alpha=-A_{L,\alpha}^T\delta A_{L,\alpha}$
  produces an \emph{exact nonzero horizontal null vector} of the bordered
  Jacobian $J(x^*)$ (establishing $\dim\ker J(x^*)\ge 1$).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Set $D_\phi:=\exp(-\frac{\ii}{2}\phi Z)=\diag(e^{-\ii\phi/2},e^{\ii\phi/2})$,
which is diagonal (hence $D_\phi^T=D_\phi$). In the $2\times 2$ matrix
representation $T^{\mathrm{plaq}}_{w,n,e,s}=\Tr((L^{(w)})^T U^{(n)} L^{(e)} (U^{(s)})^T)$,
inserting $D_\phi D_\phi^{-1}=I_2$ at every corner leaves the trace unchanged
while replacing $L^{(w)}\mapsto D_\phi L^{(w)} D_\phi$,
$U^{(n)}\mapsto D_\phi^{-1} U^{(n)} D_\phi^{-1}$,
$L^{(e)}\mapsto D_\phi L^{(e)} D_\phi$, and
$U^{(s)}\mapsto D_\phi^{-1} U^{(s)} D_\phi^{-1}$. Because $Z$ anticommutes with
the off-diagonal modes $X,J$, we have $D_\phi X D_\phi=X$ and
$D_\phi J D_\phi=J$, whereas on the diagonal modes
$(L^{(p_-)},L^{(p_+)})=(\ii\sqrt{a/2}\,Z,\sqrt{a/2}\,I)$ we have
$D_\phi(\ii Z)D_\phi=\cos\phi\,(\ii Z)+\sin\phi\,I$ and
$D_\phi I D_\phi=-\sin\phi\,(\ii Z)+\cos\phi\,I$, which is precisely the
action of $R_v(\phi)=\exp(\phi B_v)$ (and $R_h(\phi)=\exp(-\phi B_h)$ on
$U^{(n)},U^{(s)}$). Since $\eta_{p_-}=\eta_{p_+}=\eta_{q_-}=\eta_{q_+}=+1$,
$R_v(\phi)$ and $R_h(\phi)$ commute with $\diag(\eta)$, yielding both
identities in~\eqref{eq:6v-u1-tensor}.

(2) Since $R_v(\phi),R_h(\phi)\in\OO(4,\R)$, rotating the physical leg
preserves $A_{L,\alpha}^T A_{L,\alpha}=I_\chi$ and $p(C)=1$. Using
$R_\alpha(\phi)^T=R_\alpha(-\phi)$ and~\eqref{eq:6v-u1-tensor} (with
$\phi\mapsto-\phi$) in~\eqref{eq:Mtilde} gives
$\MM(\phi)=(I_\chi\otimes R_v(\phi))\MM(I_\chi\otimes R_h(\phi)^T)$. Because
$R_h(\phi)^T R_h(\phi)=I_4$ and $R_v(\phi)^T R_v(\phi)=I_4$, we obtain
$\MM(\phi)A_{L,h}(\phi)=(I_\chi\otimes R_v(\phi))\MM A_{L,h}$ and
$\MM(\phi)^T A_{L,v}(\phi)=(I_\chi\otimes R_h(\phi))\MM^T A_{L,v}$, hence
$F_v(\phi)=(I_\chi\otimes R_v(\phi))F_v$ and
$F_h(\phi)=(I_\chi\otimes R_h(\phi))F_h$. Differentiating at $\phi=0$ gives
$A_{L,\alpha}^T\delta A_{L,\alpha}\in\so(\chi,\F)$, so
$1\notin\spec(\EE_{L,\alpha}|_{\so(\chi,\F)})$ yields a unique
$(\Omega_v,\Omega_h)\in\so(\chi,\F)^2$ such that adding the infinitesimal
gauge action $(\Omega_v,\Omega_h)\cdot x^*$ cancels the vertical part
($A_{L,\alpha}^T(\delta A_{L,\alpha}+[\Omega_\alpha,A_{L,\alpha}])=0$) and
leaves a horizontal vector in $\ker J(x^*)$.
\end{proof}

\section{Generalized Two-Scale Preconditioner and Non-Normal Conditioning}\label{sec:precond}

\subsection{Exact frozen-frame Jacobian and corner decomposition}

At any $x_0=(A_{L,v},A_{L,h},C,\lambda)\in\widetilde{\mathcal{M}}_{\chi,d}(\F)$,
differentiating the frozen-frame map $\Phi_{x_0}(\xi)$ in~\eqref{eq:Phi} at
$\xi=0$ using~\eqref{eq:polar-retract} yields the exact matrix-free bordered
Jacobian action $J(x_0)\xi=D\Phi_{x_0}(0)\xi$ for $\xi=(dQ_v,dQ_h,dC,d\lambda)\in\F^N$:
writing $dA_{L,v}=A_{L,v}^\perp dQ_v$ and $dA_{L,h}=A_{L,h}^\perp dQ_h$,
\begin{align}
  dS_1^s &= dC (A_{L,h}^s)^T C^{-1} + C (dA_{L,h}^s)^T C^{-1} - S_1^s\, dC\, C^{-1}, \qquad
  dS_2^w = dA_{L,v}^w C + A_{L,v}^w dC, \label{eq:dS1S2}\\
  d\MM_{(i,e),(c,n)} &= \sum_{w,s} \widehat{T}_{wnes}\,\bigl(dS_1^s S_2^w + S_1^s dS_2^w\bigr)_{ic}, \label{eq:dM}\\
  dF_v &= d\MM\, A_{L,h} + \MM\, dA_{L,h} - \lambda(dA_{L,v} C + A_{L,v} dC) - d\lambda\, A_{L,v} C, \label{eq:dFv}\\
  dF_h &= d\MM^T A_{L,v} + \MM^T dA_{L,v} - \lambda(dA_{L,h} C^T + A_{L,h} dC^T) - d\lambda\, A_{L,h} C^T, \label{eq:dFh}
\end{align}
and $J(x_0)\xi=((A_{L,v}^\perp)^T dF_v,\; (A_{L,h}^\perp)^T dF_h,\;
A_{L,v}^T dF_v,\; \ell_C(dC))^T$. Each Jacobian--vector product costs
$O(\chi^3 d^2+\chi^2 d^4)$ via BLAS contractions.

At any fixed point $x^*$ ($F_v(x^*)=F_h(x^*)=0$), setting $dQ_v=dQ_h=0$ and
$d\lambda=0$ in~\eqref{eq:dS1S2}--\eqref{eq:dFv} decomposes the exact $(C,C)$
corner block $J_{CC}(dC):=A_{L,v}^T dF_v|_{dQ_v=dQ_h=0,d\lambda=0}$ into four
terms:
\begin{enumerate}
  \item From $dC(A_{L,h}^s)^T C^{-1} S_2^w$: pulling out $dC C^{-1}$ on the
  left and using $\MM A_{L,h}=\lambda A_{L,v} C$ yields
  $+\lambda\,\EE_{L,v}(dC\, C^{-1})\, C$ identically.
  \item From $S_1^s A_{L,v}^w dC$: substituting $A_{L,v}^w dC = S_2^w(C^{-1}dC)$
  and applying $A_{L,v}^T\MM=\lambda C A_{L,h}^T$ produces
  $+\lambda\, C\,\EE_{L,h}(C^{-1} dC)$ identically.
  \item The explicit $-\lambda A_{L,v}^T A_{L,v} dC$ term gives $-\lambda dC$.
  \item The middle perturbation $-S_1^s (dC C^{-1}) S_2^w$ gives
  $-\TT_{vh}(C^{-1} dC)$, where the single-site bulk corner channel is
  \begin{equation}\label{eq:Tvh}
    \TT_{vh}(M) := \sum_{w,n,e,s} \widehat{T}_{wnes}\,
    (A_{L,v}^e)^T C (A_{L,h}^s)^T M C^{-1} A_{L,v}^w C A_{L,h}^n.
  \end{equation}
\end{enumerate}
Thus at every fixed point $x^*$, we have the \emph{exact} four-term identity
\begin{equation}\label{eq:JCC-exact}
  J_{CC}(dC) = \lambda\,\EE_{L,v}(dC\, C^{-1})\, C
    + \lambda\, C\,\EE_{L,h}(C^{-1} dC)
    - \lambda\, dC
    - \TT_{vh}(C^{-1} dC).
\end{equation}
On the radial direction $dC=C$ ($M=I_\chi$), $\TT_{vh}(I_\chi)=A_{L,v}^T\MM A_{L,h}=\lambda C$
and $\EE_{L,\alpha}(I_\chi)=I_\chi$, so $J_{CC}(C)=0$ identically (verified
numerically to $\le 3.8\times 10^{-13}$ across all six converged benchmark
states, and $\le 1.9\times 10^{-13}$ on all five non-$C_{4v}$ regimes). Extending the
pulling-through approximation of~\cite{burgelman2026} to general signed-$C_{2v}$
and complex networks, we replace only the fourth term $\TT_{vh}(M)$ by the
factorized transfer product $\lambda\,\EE_{L,v}[C\,\EE_{L,h}(M)\,C^{-1}]\,C$
(which matches $\TT_{vh}(M)$ identically on $M=I_\chi$), obtaining
\begin{equation}\label{eq:Cvh}
  \CC_{vh}(dC) := -\lambda\,(\EE_{L,v}-\Id)\!\bigl[
    C\,(\EE_{L,h}-\Id)(C^{-1} dC)\,C^{-1}
  \bigr]\,C.
\end{equation}

\subsection{Generalized two-scale preconditioner \texorpdfstring{$J_0$}{J0}}

Define $K:=(A_{L,v}^\perp)^T \MM A_{L,h}^\perp\in\F^{(d-1)\chi\times(d-1)\chi}$
and the coupled non-symmetric Sylvester operator
\begin{equation}\label{eq:Lvh}
  \LL_{vh}(dQ_v,dQ_h) := \bigl(K\, dQ_h - \lambda\, dQ_v C,\;\;
                                K^T dQ_v - \lambda\, dQ_h C^T\bigr).
\end{equation}
Dropping the $O(dQ)$ terms inside $d\MM$ yields the \emph{generalized
two-scale block-upper-triangular preconditioner}
\begin{equation}\label{eq:J0}
  J_0 := \begin{pmatrix}
    \LL_{vh} & \BB_{vh} & 0 \\
    0        & \CC_{vh} & -C \\
    0        & \ell_C   & 0
  \end{pmatrix}
  = \begin{pmatrix} \LL_{vh} & \widetilde{\BB}_{vh} \\ 0 & D_{vh} \end{pmatrix},
\end{equation}
where $\BB_{vh}(dC):=((A_{L,v}^\perp)^T dF_v,\; (A_{L,h}^\perp)^T dF_h)|_{dQ=0,d\lambda=0}$
(and $\widetilde{\BB}_{vh}(dC,d\lambda)$ includes the $d\lambda$ column,
computed in a single call to $J(0,0,dC,d\lambda)$) and $D_{vh}$ is the
$(\chi^2+1)\times(\chi^2+1)$ bordered corner block.

To diagnose non-Hermitian conditioning cleanly for $\chi\ge 2$, choose
symmetric square roots $X_v=(CC^T)^{1/2}$ and $X_h=(C^T C)^{1/2}$ directly
from $CC^T$ and $C^T C$ (avoiding the branch-squaring loss of taking fourth
roots of $L_\alpha=(CC^T)^2$ over $\C$), and set
$A_{s,\alpha}^p:=X_\alpha^{-1} A_{L,\alpha}^p X_\alpha$ (so
$A_{L,\alpha}^p=X_\alpha A_{s,\alpha}^p X_\alpha^{-1}$) and
$\EE_{s,\alpha}(M):=\sum_p A_{s,\alpha}^p M (A_{s,\alpha}^p)^T$. With the
congruence map $D_{X_\alpha}(M):=X_\alpha M X_\alpha$ (using $X_\alpha^T=X_\alpha$),
direct substitution yields the exact similarity
\begin{equation}\label{eq:sym-congruence}
  \EE_{L,\alpha} = D_{X_\alpha}^{-1}\circ \EE_{s,\alpha}^T \circ D_{X_\alpha},
\end{equation}
where $\EE_{s,\alpha}^T(M)=\sum_p (A_{s,\alpha}^p)^T M A_{s,\alpha}^p$ is the
bilinear transpose of $\EE_{s,\alpha}$. Since $\EE_{L,\alpha}(I_\chi)=I_\chi$, applying $D_{X_\alpha}$ gives
$\EE_{s,\alpha}^T(X_\alpha^2)=X_\alpha^2$. At any compatible state where
$\EE_{R,\alpha}(L_\alpha)=L_\alpha$ (with $L_\alpha=X_\alpha^4$), we likewise
have $\EE_{s,\alpha}(X_\alpha^2)=X_\alpha^2$; setting
$u_\alpha:=\mathrm{vec}(X_\alpha^2)$, both $\EE_{s,\alpha}$ and
$\EE_{s,\alpha}^T$ leave the hyperplane $\ker(u_\alpha^T)$ invariant, and
$D_{X_\alpha}$ maps $\ker(\Tr(L_\alpha\,\cdot))$ bijectively onto
$\ker(u_\alpha^T)$ because
$\Tr(L_\alpha M)=\Tr(X_\alpha^2 D_{X_\alpha}(M))=u_\alpha^T\mathrm{vec}(D_{X_\alpha}(M))$.
Let $Q_{\perp,\alpha}\in\C^{\chi^2\times(\chi^2-1)}$ have Euclidean-orthonormal
columns spanning $\ker(u_\alpha^T)$ ($Q_{\perp,\alpha}^H Q_{\perp,\alpha}=I_{\chi^2-1}$,
$u_\alpha^T Q_{\perp,\alpha}=0$). At compatible states,
$(\EE_{s,\alpha}^T-\Id)Q_{\perp,\alpha}=Q_{\perp,\alpha} B_\alpha^{(T)}$ with
$B_\alpha^{(T)}:=Q_{\perp,\alpha}^H(\EE_{s,\alpha}^T-\Id)Q_{\perp,\alpha}$
and $Q_{\perp,\alpha}$ is a Euclidean isometry onto $\ker(u_\alpha^T)$ (at
incompatible warm-up iterates, $B_\alpha^{(T)}$ is the orthogonal compression
onto $\ker(u_\alpha^T)$), so the exact transposed restricted resolvent norm and
non-normality amplification factor governing $\EE_{L,\alpha}$ at compatible
states are
\begin{equation}\label{eq:resolvent-nn}
\begin{aligned}
  \|R_{s,\alpha}^{(T)}\|_{F\to F}
  &:= \bigl\|\bigl((\EE_{s,\alpha}^T-\Id)\big|_{\ker(u_\alpha^T)}\bigr)^{-1}\bigr\|_{2\to 2}
  = \frac{1}{\sigma_{\min}\bigl(Q_{\perp,\alpha}^H (\EE_{s,\alpha}^T-\Id) Q_{\perp,\alpha}\bigr)}, \\
  \alpha_{\mathrm{nn},\alpha} &:= \|R_{s,\alpha}^{(T)}\|_{F\to F}\, d_1(\EE_\alpha) \ge 1,
\end{aligned}
\end{equation}
where $d_1(\EE_\alpha):=\min_{\mu\in\spec(\EE_\alpha)\setminus\{1\}} |1-\mu|$
(assuming $1$ is simple and $\chi\ge 2$; for $\chi=1$ the complement is
zero-dimensional), bounded below by the radial gap
$g_\alpha:=1-\max_{\mu\neq 1}|\mu|\le d_1(\EE_\alpha)$. Whenever the
symmetric-gauge edges satisfy reflection compatibility
$(A_{s,\alpha}^p)^T=\eta_p A_{s,\alpha}^p$, we have
$\EE_{s,\alpha}^T=\EE_{s,\alpha}$ identically, so $R_{s,\alpha}^{(T)}=R_{s,\alpha}$;
over $\R$ (even without reflection compatibility), $\ker(u_\alpha^T)=u_\alpha^\perp$
is Euclidean-orthogonal so $\|R_{s,\alpha}^{(T)}\|_{F\to F}=\|R_{s,\alpha}\|_{F\to F}$,
whereas over $\C$ without reflection compatibility the two restricted norms can
differ because $u_\alpha^T\neq u_\alpha^H$.

\begin{theorem}[Invertibility, chained compatibility, and two-scale conditioning of $J_0$]\label{thm:precond}
Let $x=(A_{L,v},A_{L,h},C,\lambda)\in\mathcal{M}_{\chi,d}(\F)$ satisfy
$\lambda\neq 0$, $\EE_{R,v}(L_v)=L_v$, and $\EE_{R,h}(L_h)=L_h$. Suppose that:
(a)~$1$ is a simple eigenvalue of both $\EE_{L,v}$ and $\EE_{L,h}$; and
(b)~$\spec(KK^T)\cap\spec(\lambda^2 CC^T)=\emptyset$. Then $J_0$ is invertible,
and for any right-hand side $r=(r_{Q,v},r_{Q,h},r_C,r_n)\in\F^N$,
$\xi=(dQ_v,dQ_h,dC,d\lambda)=J_0^{-1}r$ satisfies:
\begin{enumerate}
  \item \emph{Exact chained corner solve at compatible states.} Setting
  \begin{equation}\label{eq:corner-solve}
    d\lambda := -\ell_C(r_C), \qquad
    Y_1 := -\lambda^{-1}(r_C + d\lambda\, C)C^{-1} = -\lambda^{-1} P_C(r_C) C^{-1},
  \end{equation}
  where $P_C(M):=M - C\ell_C(M)$, we have $\Tr(L_v Y_1)=0$ identically.
  Hence $(\EE_{L,v}-\Id)(Z)=Y_1$ admits a unique solution $Z$ with
  $\Tr(L_v Z)=0$. Setting $Y_2:=C^{-1}ZC$, we have $\Tr(L_h Y_2)=0$
  identically, so $(\EE_{L,h}-\Id)(W)=Y_2$ admits a unique solution $W$ with
  $\Tr(L_h W)=0$. Finally, $dC:=CW+r_n C$ satisfies $\CC_{vh}(dC)-d\lambda C=r_C$
  and $\ell_C(dC)=r_n$ identically.

  \item \emph{Coupled non-symmetric Sylvester inversion (diagonal and general
  Schur paths).} Subtracting
  $(\tilde{r}_{Q,v},\tilde{r}_{Q,h}):=(r_{Q,v},r_{Q,h})-\widetilde{\BB}_{vh}(dC,d\lambda)$,
  whenever $K=U_K \Sigma_K V_K^T$ and $C=U_C \Sigma_C V_C^T$ admit
  real or complex-orthogonal SVDs with diagonal entries $\kappa_i,\sigma_j$,
  $\LL_{vh}(dQ_v,dQ_h)=(\tilde{r}_{Q,v},\tilde{r}_{Q,h})$ decouples into
  $(d-1)\chi^2$ independent $2\times 2$ scalar systems
  \begin{equation}\label{eq:sylv-2x2}
    \widehat{dQ}_{v,ij} = \frac{\lambda\sigma_j \widehat{r}_{v,ij} + \kappa_i \widehat{r}_{h,ij}}{\kappa_i^2 - (\lambda\sigma_j)^2},
    \qquad
    \widehat{dQ}_{h,ij} = \frac{\kappa_i \widehat{r}_{v,ij} + \lambda\sigma_j \widehat{r}_{h,ij}}{\kappa_i^2 - (\lambda\sigma_j)^2},
  \end{equation}
  where $\widehat{r}_v=U_K^T \tilde{r}_{Q,v} V_C$,
  $\widehat{r}_h=V_K^T \tilde{r}_{Q,h} U_C$, $dQ_v=U_K\widehat{dQ}_v U_C^T$,
  and $dQ_h=V_K\widehat{dQ}_h V_C^T$. In full generality---even when $K$ or
  $CC^T$ is defective over $\C$---eliminating $dQ_h$ yields the exact matrix
  Sylvester equation
  \begin{equation}\label{eq:sylv-elim}
    (KK^T)\, dQ_v - \lambda^2 dQ_v\,(CC^T) = K\tilde{r}_{Q,h} + \lambda \tilde{r}_{Q,v} C^T,
  \end{equation}
  which reduces via a unitary Schur decomposition $CC^T=ZTZ^H$ ($T$ upper
  triangular) to $\chi$ forward-coupled $(d-1)\chi\times(d-1)\chi$ linear
  systems $(KK^T-\lambda^2 T_{jj}I)Y_{\cdot,j}=(K\tilde{r}_{Q,h}+\lambda\tilde{r}_{Q,v}C^T)Z_{\cdot,j}
  +\lambda^2\sum_{l<j}T_{lj}Y_{\cdot,l}$, followed by $dQ_v=YZ^H$ and
  $dQ_h=\lambda^{-1}(K^T dQ_v-\tilde{r}_{Q,h})C^{-T}$.

  \item \emph{Exact induced $F\to F$ two-scale operator norm bounds.}
  Let $P_C(M):=M-C\ell_C(M)$ denote the oblique projection onto $\ker(\ell_C)$
  along $C$, whose induced norm is
  \begin{equation}\label{eq:PC-norm}
    \|P_C\|_{F\to F} = \begin{cases}
      0, & \chi = 1,\\
      \|C\|_F\,\|CC^T C\|_F, & \chi \ge 2.
    \end{cases}
  \end{equation}
  For $\chi=1$, $\ker(\ell_C)=\{0\}$ and $\|D_{vh}^{-1}\|_{F\to F}\le \|C\|_F+\|CC^T C\|_F$.
  For $\chi\ge 2$, setting
  $R_{L,\alpha}:=((\EE_{L,\alpha}-\Id)|_{\Tr(L_\alpha\cdot)=0})^{-1}$, the
  full bordered corner block $D_{vh}$ satisfies
  \begin{equation}\label{eq:Dvh-bound}
    \|D_{vh}^{-1}\|_{F\to F}
    \le |\lambda|^{-1}\,\kappa_2(C)^2\,\|P_C\|_{F\to F}\,
        \|R_{L,v}\|_{F\to F}\,\|R_{L,h}\|_{F\to F}
        + \|C\|_F + \|CC^T C\|_F,
  \end{equation}
  where~\eqref{eq:sym-congruence} gives
  $\|R_{L,\alpha}\|_{F\to F}\le\kappa_2(X_\alpha)^2\|R_{s,\alpha}^{(T)}\|_{F\to F}$.
  Moreover, when $K$ and $C$ admit bilinear SVDs with
  $\delta_{\mathrm{sylv}}:=\min_{i,j,\pm}|\lambda\sigma_j\pm\kappa_i|>0$,
  \begin{equation}\label{eq:Lvh-bound}
    \|\LL_{vh}^{-1}\|_{F\to F}
    \le \frac{\Gamma_{\mathrm{svd}}}{\delta_{\mathrm{sylv}}},
    \qquad
    \Gamma_{\mathrm{svd}} := \max(\|U_K\|_2\|U_C\|_2,\|V_K\|_2\|V_C\|_2)\,
                             \max(\|U_K^T\|_2\|V_C\|_2,\|V_K^T\|_2\|U_C\|_2),
  \end{equation}
  which reduces over $\R$ to $\Gamma_{\mathrm{svd}}=1$ and
  $\delta_{\mathrm{sylv}}=|\lambda|\sigma_{\min}(C)-\sigma_{\max}(K)=\Delta$
  whenever $\Delta>0$. Finally, at every real reflection-compatible
  signed-$C_{2v}$ state ($\F=\R$, $(A_{s,\alpha}^p)^T=\eta_p A_{s,\alpha}^p$),
  $\EE_{s,\alpha}$ is real symmetric (hence normal), so
  $\EE_{s,\alpha}^T=\EE_{s,\alpha}$, $\alpha_{\mathrm{nn},\alpha}=1$, and
  $\|R_{s,\alpha}^{(T)}\|_{F\to F}=\|R_{s,\alpha}\|_{F\to F}=d_1(\EE_\alpha)^{-1}$.
  Provided $g_\alpha:=1-\max_{\mu\neq 1}|\mu|>0$ (ruling out peripheral
  nontrivial eigenvalues with $|\mu|=1$, such as $\mu=-1$, where $d_1>0$ yet
  $g_\alpha=0$), we have $d_1(\EE_\alpha)^{-1}=g_\alpha^{-1}$ \emph{if and
  only if} the maximum nontrivial modulus $\mu_{\max}:=\max_{\mu\neq 1}|\mu|<1$
  is attained by a nonnegative real eigenvalue
  $\mu_{\max}\in\spec(\EE_\alpha)\setminus\{1\}$. Over $\C$, under reflection
  compatibility $(A_{s,\alpha}^p)^T=\eta_p A_{s,\alpha}^p$, $\EE_{s,\alpha}$ is
  complex-symmetric ($\EE_{s,\alpha}^T=\EE_{s,\alpha}$) yet generically
  non-Hermitian ($\EE_{s,\alpha}^H\neq\EE_{s,\alpha}$), permitting
  $\alpha_{\mathrm{nn},\alpha}>1$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $\EE_{R,v}$ is the bilinear transpose of $\EE_{L,v}$ and
$\EE_{R,v}(L_v)=L_v$, $\Tr(L_v(\EE_{L,v}-\Id)[M])=\Tr((\EE_{R,v}-\Id)(L_v)M)=0$
for all $M$. Taking $\ell_C(\cdot)=\Tr(C^T C C^T\cdot)$ of
$\CC_{vh}(dC)-d\lambda C=r_C$ and using $C\cdot C^T C C^T=L_v$ cyclically gives
$\ell_C(\CC_{vh}(dC))=0$ while $\ell_C(C)=p(C)=1$, proving
$d\lambda=-\ell_C(r_C)$ and
$\Tr(L_v Y_1)=-\lambda^{-1}(\ell_C(r_C)+d\lambda)=0$. By simplicity of
eigenvalue $1$, $\EE_{L,v}-\Id$ is an isomorphism on
$\mathcal{V}_v=\{M:\Tr(L_v M)=0\}$, giving a unique $Z\in\mathcal{V}_v$.
For every $C\in\GL(\chi,\F)$, the exact matrix identity
\begin{equation}\label{eq:chain-id}
  C L_h C^{-1} = C (C^T C)^2 C^{-1} = (C C^T)^2 = L_v
\end{equation}
implies $\Tr(L_h Y_2)=\Tr(L_h C^{-1} Z C)=\Tr(C L_h C^{-1} Z)=\Tr(L_v Z)=0$,
yielding a unique $W\in\mathcal{V}_h=\{M:\Tr(L_h M)=0\}$. Setting
$dC=CW+r_n C$ gives $\ell_C(dC)=\Tr(L_h W)+r_n p(C)=r_n$ and
$\CC_{vh}(dC)=-\lambda(\EE_{L,v}-\Id)[C Y_2 C^{-1}]C=-\lambda Y_1 C=r_C+d\lambda C$.

(2) Left- and right-multiplying~\eqref{eq:Lvh} by $(U_K^T,V_C)$ and
$(V_K^T,U_C)$ yields the $2\times 2$ scalar matrix
$S_{ij}=\left(\begin{smallmatrix}-\lambda\sigma_j&\kappa_i\\\kappa_i&-\lambda\sigma_j\end{smallmatrix}\right)$
with determinant $(\lambda\sigma_j)^2-\kappa_i^2\neq 0$, giving~\eqref{eq:sylv-2x2}.
In general, left-multiplying $K^T dQ_v-\lambda dQ_h C^T=\tilde{r}_{Q,h}$ by $K$
and substituting $K dQ_h=\tilde{r}_{Q,v}+\lambda dQ_v C$ yields
$KK^T dQ_v - \lambda(\tilde{r}_{Q,v}+\lambda dQ_v C)C^T = K\tilde{r}_{Q,h}$,
which rearranges to~\eqref{eq:sylv-elim}. Substituting $CC^T=ZTZ^H$ and
$Y=dQ_v Z$ gives $(KK^T)Y - \lambda^2 YT=(K\tilde{r}_{Q,h}+\lambda\tilde{r}_{Q,v}C^T)Z$,
whose $j$-th column is nonsingular because $\spec(KK^T)\cap\spec(\lambda^2 CC^T)=\emptyset$
ensures $\lambda^2 T_{jj}\notin\spec(KK^T)$; back-substitution for $dQ_h$ uses
invertibility of $C^T$ and $\lambda\neq 0$.

(3) For $\chi=1$, normalization $C^4=1$ implies $P_C(M)=M-C(C^3 M)=0$, so
$\|P_C\|_{F\to F}=0$, $Y_1=0$, $W=0$, $dC=r_n C$, and $d\lambda=-\ell_C(r_C)$,
giving $\|D_{vh}^{-1}\|_{F\to F}\le\|C\|_F+\|CC^T C\|_F$. For $\chi\ge 2$,
$P_C$ is a nontrivial oblique projection of rank $\chi^2-1$ whose complement
$I-P_C=C\ell_C(\cdot)$ has rank $1$, so
$\|P_C\|_{F\to F}=\|I-P_C\|_{F\to F}=\|C\|_F\|CC^T C\|_F$~\cite{szyld2006}.
Writing $dC=CW+r_n C$ and $d\lambda=-\ell_C(r_C)$ with
$\|dC\|_F\le\|C\|_2\|W\|_F+|r_n|\|C\|_F$,
$\|W\|_F\le\|R_{L,h}\|_{F\to F}\kappa_2(C)\|R_{L,v}\|_{F\to F}|\lambda|^{-1}\|C^{-1}\|_2\|P_C\|_{F\to F}\|r_C\|_F$,
and $|d\lambda|\le\|CC^T C\|_F\|r_C\|_F$ yields~\eqref{eq:Dvh-bound}.
Since~\eqref{eq:sym-congruence} gives
$R_{L,\alpha}=D_{X_\alpha}^{-1}\circ R_{s,\alpha}^{(T)}\circ D_{X_\alpha}$ on
$\ker(\Tr(L_\alpha\,\cdot))$ with $\|D_{X_\alpha}\|_{F\to F}=\|X_\alpha\|_2^2$
and $\|D_{X_\alpha}^{-1}\|_{F\to F}=\|X_\alpha^{-1}\|_2^2$, we obtain
$\|R_{L,\alpha}\|_{F\to F}\le\kappa_2(X_\alpha)^2\|R_{s,\alpha}^{(T)}\|_{F\to F}$.
For~\eqref{eq:Lvh-bound}, every $2\times 2$ block $S_{ij}$ is unitarily
diagonalized by the Hadamard matrix
$\frac{1}{\sqrt{2}}\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$
with eigenvalues $-\lambda\sigma_j\pm\kappa_i$, so $\|S_{ij}^{-1}\|_2
=\max_\pm|\lambda\sigma_j\pm\kappa_i|^{-1}\le\delta_{\mathrm{sylv}}^{-1}$
over both $\R$ and $\C$; multiplying by the forward and inverse basis-change
norms yields~\eqref{eq:Lvh-bound} (and $\Gamma_{\mathrm{svd}}=1$ over $\R$
because $U_K,V_K,U_C,V_C$ are orthogonal). Finally, when
$(A_{s,\alpha}^p)^T=\eta_p A_{s,\alpha}^p$ ($\eta_p^2=1$),
$\EE_{s,\alpha}^T(M)=\sum_p (A_{s,\alpha}^p)^T M A_{s,\alpha}^p
=\sum_p\eta_p^2 A_{s,\alpha}^p M (A_{s,\alpha}^p)^T=\EE_{s,\alpha}(M)$, so
$\EE_{s,\alpha}$ is complex-symmetric over $\C$ and real-symmetric (hence
normal, with $\alpha_{\mathrm{nn},\alpha}=1$) over $\R$. In the normal case,
$d_1(\EE_\alpha)=\min_{\mu\neq 1}|1-\mu|\ge 1-\mu_{\max}=g_\alpha$, with
equality if and only if some $\mu\in\spec(\EE_\alpha)\setminus\{1\}$ satisfies
$|1-\mu|=1-\mu_{\max}$, which forces $\mu=\mu_{\max}\in[0,\infty)$.
\end{proof}

\begin{remark}[Projected preconditioner and exact scalar discrepancy away from compatibility]\label{rem:projected}
At general warm-up or intermediate Newton iterates where
$\EE_{R,\alpha}(L_\alpha)\neq L_\alpha$, the subspace
$\ker(\Tr(L_\alpha\,\cdot))$ need not be invariant under
$A_\alpha:=\EE_{L,\alpha}-\Id$, so the unprojected restricted inverse
$R_{L,\alpha}$ is generally undefined. Letting
$P_\alpha(M):=M-I_\chi\Tr(L_\alpha M)$ denote the projection onto
$\ker(\Tr(L_\alpha\,\cdot))$ along $I_\chi$, our implementation solves the
shifted system $(A_\alpha+|I_\chi\rangle\langle L_\alpha|)\widetilde{Z}=Y$ and
sets $Z:=P_\alpha\widetilde{Z}$, which applies the well-defined
\emph{projected inverse}
$\widehat{R}_\alpha:=\bigl(P_\alpha A_\alpha|_{\ker(\Tr(L_\alpha\,\cdot))}\bigr)^{-1}$
whenever it exists (using $A_\alpha(I_\chi)=0$ identically on
$\widetilde{\mathcal{M}}_{\chi,d}(\F)$). Indeed, $A_\alpha(Z)=A_\alpha(\widetilde{Z})$
and $\Tr(L_\alpha Y)=0$ give
$A_\alpha(Z)=Y+\Tr(L_\alpha A_\alpha(Z))I_\chi$ for both $\alpha=v,h$; since
$A_v(I_\chi)=0$ kills the scalar term from $\alpha=h$, substituting $dC=CW+r_n C$
into~\eqref{eq:Cvh} yields
\[
  \CC_{vh}(dC) - \bigl(d\lambda_{\mathrm{impl}} - \lambda\Tr(L_v A_v(Z))\bigr) C = r_C,
  \qquad \ell_C(dC)=r_n.
\]
Hence the corner increment $dC$ agrees identically with the exact bordered
corner solve, while the scalar discrepancy obeys the exact formula
\begin{equation}\label{eq:dlam-exact}
  d\lambda_{\mathrm{impl}} - d\lambda_{\mathrm{exact}}
  = \lambda\,\Tr\bigl((\EE_{R,v}(L_v)-L_v)\,Z\bigr),
  \qquad
  |d\lambda_{\mathrm{impl}} - d\lambda_{\mathrm{exact}}|
  \le |\lambda|\,\|\EE_{R,v}(L_v)-L_v\|_F\,\|Z\|_F
\end{equation}
(verified against independently assembled dense $J_0$ matrices across all six
Table~\ref{tab:precond} cases, and vanishing identically at every compatible
state). We also note that Krylov acceleration by $J_0$ relies on spectral
clustering of $JJ_0^{-1}$ rather than smallness of the operator norm
$\|J_0^{-1}\|_2\|J-J_0\|_2$ (which measures $\sim 1.6\times 10^2$--$3.6\times 10^3$
across Table~\ref{tab:precond} even while outer GMRES iterations drop by
$3.9\times$--$>34.8\times$).
\end{remark}

\subsection{Inner corner solvers: shifted LU, deflated GMRES, and outer FGMRES}\label{sec:deflation}

For small bond dimensions ($\chi\le 12$, used in our production physics and
cold-start stress benchmarks), forming the shifted $\chi^2\times\chi^2$
operator $A_\alpha:=\EE_{L,\alpha}-\Id+|I_\chi\rangle\langle L_\alpha|$ and
factoring it via dense LU once per Newton step costs $O(\chi^6)$ setup and
$O(\chi^4)$ per outer GMRES iteration. To demonstrate matrix-free scalability
for larger $\chi$, we also implement \emph{deflated non-Hermitian GMRES}
(evaluated in Table~\ref{tab:precond}): we build a Hermitian-orthonormal basis
$Q_\alpha\in\F^{\chi^2\times k}$ targeting subleading eigenvectors of
$\EE_{L,\alpha}$ near $1$ (via dense \texttt{eig} choosing the globally closest
$k$ modes to $1$ for $\chi^2\le 64$, or via sparse largest-modulus Arnoldi
\texttt{eigs} warm-started with the previous Newton step's leading vector and
selecting the $k$ vectors closest to $1$ within that leading subspace for
$\chi^2>64$; exact globally closest-to-$1$ selection at very large $\chi$ would
employ shift-and-invert around $1$). Forming the $k\times k$ Galerkin
compression $H_\alpha:=Q_\alpha^H A_\alpha Q_\alpha$ (falling back to
undeflated inner GMRES if $H_\alpha$ is singular), we solve
\begin{equation}\label{eq:defl-gmres}
  \bigl(I - A_\alpha Q_\alpha H_\alpha^{-1} Q_\alpha^H\bigr) A_\alpha z
  = \bigl(I - A_\alpha Q_\alpha H_\alpha^{-1} Q_\alpha^H\bigr) b,
  \qquad
  x = Q_\alpha H_\alpha^{-1} Q_\alpha^H b + z - Q_\alpha H_\alpha^{-1} Q_\alpha^H A_\alpha z.
\end{equation}
Because iterative inner solves make the preconditioner action slightly
iteration-dependent, our implementation automatically pairs iterative inner
solvers (\texttt{deflated\_gmres}) with \emph{right-preconditioned flexible
GMRES} (FGMRES~\cite{saad1993}), which stores the preconditioned basis vectors
$Z_m=[z_1,\dots,z_m]$, preserves minimal-residual Krylov optimality over
$\mathrm{span}(Z_m)$ in exact arithmetic (up to finite-precision rounding in
practice), enforces a strict outer FGMRES operator-application budget
(separate from the preconditioner evaluations $J_0^{-1}$ invoked once per outer
Arnoldi step, including their internal coupling action), and
explicitly verifies the floating-point true residual $b-Ax$ of the returned
solution (evaluated with the supplied operator) before reporting convergence.
Sticky inner non-convergence counters and outer linear-error/status histories
are tracked across all Newton paths; the benchmark receipt persists full
step-by-step outer status and linear-error histories (including rejected
Phase~1 trial solves) for all six production physics runs and supplementary
matched-start/Lee--Yang controls, outer and inner convergence counters for the
deflated preconditioner ablation, and aggregate non-convergence totals across
the $24$-trial cold-start stress test. At
inner tolerance $10^{-12}$, FGMRES with deflated inner solves matches exact
shifted LU Krylov iteration counts identically across all six benchmark cases
(plus $1$ explicit true-residual verification matvec; Table~\ref{tab:precond}).

\section{Two-Scale Kantorovich Analysis and Automatic Hand-Over}\label{sec:kantorovich}

\subsection{Fixed-chart two-scale Kantorovich theorem}

Let $x_0=(A_{L,v,0},A_{L,h,0},C_0,\lambda_0)\in\mathcal{M}_{\chi,d}(\F)$ have
nonsingular frozen-frame bordered Jacobian $J(x_0)=D\Phi_{x_0}(0)$ (an
explicit hypothesis below; analyticity of $\Phi_{x_0}$ is guaranteed by
Theorem~\ref{thm:manifold}(4)). Fix $\theta\in(0,1)$ and $\bar{r}>0$ such
that the ball $B(0,\bar{r})\subset\F^N$ lies inside the invertibility tube
\begin{equation}\label{eq:tube}
  \mathcal{U}_\theta(x_0) := \Bigl\{
    \xi=(dQ_v,dQ_h,dC,d\lambda)\in\F^N \;:\;
    \|dQ_v\|_2\le\theta,\; \|dQ_h\|_2\le\theta,\; \|C_0^{-1}dC\|_2\le\theta
  \Bigr\} \subset \mathcal{D}_{x_0}
\end{equation}
(note that $B(0,\bar{r})\subset\mathcal{U}_\theta(x_0)$ forces
$\bar{r}\le\theta<1$).

\begin{theorem}[Fixed-chart two-scale affine-invariant Kantorovich theorem]\label{thm:kantorovich}
Let $x_0\in\mathcal{M}_{\chi,d}(\F)$ have nonsingular Jacobian
$J(x_0)=D\Phi_{x_0}(0)$, and let
$\beta_0:=\|J(x_0)^{-1}\Phi_{x_0}(0)\|_2$ be the norm of the first Newton step.
Let $\omega_{\min}$ denote the optimal affine-invariant Lipschitz constant of
$\Phi_{x_0}$ on $B(0,\bar{r})\subset\mathcal{U}_\theta(x_0)$, i.e.\ the
infimum of all $\omega\ge 0$ satisfying
\begin{equation}\label{eq:aff-lip}
  \bigl\|J(x_0)^{-1}\bigl(D\Phi_{x_0}(\xi) - D\Phi_{x_0}(\eta)\bigr)\bigr\|_2
  \le \omega\,\|\xi-\eta\|_2
  \qquad \forall\,\xi,\eta\in B(0,\bar{r})\subset\mathcal{U}_\theta(x_0).
\end{equation}
\begin{enumerate}
  \item \emph{Quadratic convergence and local slice uniqueness.} If $\beta_0=0$,
  then $\xi^*=0$ is already a zero ($\xi_k\equiv 0$). Otherwise ($\beta_0>0$),
  for any $\omega\ge\omega_{\min}$ satisfying the \emph{strict} Kantorovich
  condition
  \begin{equation}\label{eq:kant-cond}
    h_0 := \omega\,\beta_0 < \frac{1}{2}
    \qquad\text{and}\qquad
    r_- := \frac{1-\sqrt{1-2h_0}}{\omega} \le \bar{r},
  \end{equation}
  the fixed-chart Newton iterates
  $\xi_{k+1}=\xi_k - D\Phi_{x_0}(\xi_k)^{-1}\Phi_{x_0}(\xi_k)$ ($\xi_0=0$)
  remain in $B(0,r_-)$ and converge to a unique zero
  $\xi^*\in\overline{B}(0,r_-)$ (giving a normalized pulling-through fixed
  point $x^*=\widetilde{R}_{x_0}(\xi^*)\in\mathcal{M}_{\chi,d}(\F)$ whenever
  $A_{L,\alpha}(\xi^*)^T A_{L,\alpha,0}$ is nonsingular) with quadratic
  estimates
  \begin{equation}\label{eq:quad-rate}
    \|\xi_{k+1}-\xi^*\|_2 \le \frac{\omega}{2(1-\omega r_-)}\,\|\xi_k-\xi^*\|_2^2,
    \qquad
    \|\Delta\xi_{k+1}\|_2 \le \frac{\omega}{2(1-\omega\|\xi_{k+1}\|_2)}\,\|\Delta\xi_k\|_2^2
  \end{equation}
  for all $k\ge 0$. (At the boundary $h_0=\frac{1}{2}$, existence and
  convergence still hold, but the rate may be only linear.)

  \item \emph{Sharp cubic inverse-corner Hessian bound and conditional
  multiplicative two-scale estimate.} On $B(0,\bar{r})\subset\mathcal{U}_\theta(x_0)$,
  the second Fr\'echet derivative of $\Phi_{x_0}$ satisfies
  \begin{equation}\label{eq:D2F-bound}
    \sup_{\xi\in B(0,\bar{r})}\|D^2\Phi_{x_0}(\xi)\|
    \le \frac{c(x_0,T,\bar{r})}{(1-\theta)^3\,\sigma_{\min}(C_0)^3},
  \end{equation}
  where $c(x_0,T,\bar{r})$ depends continuously on $\|T\|_F$, $|\lambda_0|$,
  $\|C_0\|_2$, $\theta$, and the frame norms $\|A_{L,\alpha,0}\|_2$ and
  $\|A_{L,\alpha,0}^\perp\|_2$ (explicitly tracking noncompactness of complex
  Stiefel frames), and the cubic exponent $\sigma_{\min}(C_0)^{-3}$ is sharp in
  general. Moreover, assume \emph{additionally} that $x_0$ satisfies the
  invertibility hypotheses of Theorem~\ref{thm:precond} ($\lambda_0\neq 0$,
  $\EE_{R,\alpha}(L_\alpha)=L_\alpha$, simple eigenvalue $1$ of
  $\EE_{L,\alpha}$, and $\spec(K_0 K_0^T)\cap\spec(\lambda_0^2 C_0 C_0^T)=\emptyset$;
  note that nonsingularity of $J(x_0)$ alone does not imply invertibility of
  $J_0$). Then $J_0$ is invertible and satisfies the exact multiplicative
  two-scale bound
  \begin{equation}\label{eq:tri-inv}
    \|J_0^{-1}\|_{F\to F}
    \le \|\LL_{vh}^{-1}\|_{F\to F}
      + \|D_{vh}^{-1}\|_{F\to F}
      + \|\LL_{vh}^{-1}\|_{F\to F}\,\|\widetilde{\BB}_{vh}\|_{F\to F}\,\|D_{vh}^{-1}\|_{F\to F}.
  \end{equation}
  Whenever an equivalence bound
  $\|J(x_0)^{-1}\|_{F\to F}\le c_{\mathrm{pre}}\|J_0^{-1}\|_{F\to F}$ holds
  (for instance with $c_{\mathrm{pre}}=\|J(x_0)^{-1}J_0\|_{F\to F}$), the
  optimal Lipschitz constant $\omega_{\min}$ satisfies the explicit admissible
  upper bound
  \[
    \omega_{\min} \le c_{\mathrm{pre}}\,\|J_0^{-1}\|_{F\to F}\,
    \sup_{\xi\in B(0,\bar{r})}\|D^2\Phi_{x_0}(\xi)\|,
  \]
  showing that both small scales---the Sylvester separation
  $\delta_{\mathrm{sylv}}$ and (for $\chi\ge 2$) the coupled transfer-matrix
  resolvent product $\|R_{L,v}\|_{F\to F}\|R_{L,h}\|_{F\to F}$---enter the
  certified Kantorovich bound additively on the diagonal blocks and
  \emph{multiplicatively} through the off-diagonal coupling
  $-\LL_{vh}^{-1}\widetilde{\BB}_{vh} D_{vh}^{-1}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) If $\beta_0=0$, $\Phi_{x_0}(0)=0$ immediately. For $\beta_0>0$, apply the
affine-invariant Newton--Kantorovich theorem
(Deuflhard~\cite[Theorem~2.1]{deuflhard2004}) to the analytic map
$\Phi_{x_0}:B(0,\bar{r})\subset\F^N\to\F^N$ using the Banach lemma on
$J(x_0)^{-1}D\Phi_{x_0}(\xi_{k+1})$ (giving the denominator
$1-\omega\|\xi_{k+1}\|_2>0$ in the consecutive-step bound~\eqref{eq:quad-rate}
and $1-\omega r_->0$ for $h_0<1/2$). By Theorem~\ref{thm:manifold}(4),
$\Phi_{x_0}(\xi^*)=0$ implies $(F_v,F_h,F_n)(\widetilde{R}_{x_0}(\xi^*))=0$
whenever $A_{L,\alpha}(\xi^*)^T A_{L,\alpha,0}$ is nonsingular.

(2) In $\MM(\widetilde{R}_{x_0}(\xi))$, the corner inverse enters through
$S_1^s(\xi)=(C_0+dC)A_{L,h}^s(\xi)^T(C_0+dC)^{-1}$, and each block of
$\Phi_{x_0}$ is a sum of fixed linear projections of multilinear products of
$A_{L,\alpha}(\xi)=R_{\mathrm{St}}(A_{L,\alpha,0},A_{L,\alpha,0}^\perp dQ_\alpha)$,
$C_0+dC$, $(C_0+dC)^{-1}$, and $\lambda_0+d\lambda$, together with the degree-$4$
polynomial $F_n(C_0+dC)$. On $B(0,\bar{r})\subset\mathcal{U}_\theta(x_0)$
(where $\bar{r}\le\theta<1$), the Neumann series
$(I_\chi+C_0^{-1}dC)^{-1}$ yields
$\|(C_0+dC)^{-1}\|_2\le((1-\theta)\sigma_{\min}(C_0))^{-1}$, while the
binomial series for $(I_\chi+dQ_\alpha^T dQ_\alpha)^{-1/2}$ bounds
$\|R_{\mathrm{St}}\|_2$, $\|DR_{\mathrm{St}}\|$, and $\|D^2 R_{\mathrm{St}}\|$
uniformly by analytic functions of $\theta<1$ and the frame norms
$\|A_{L,\alpha,0}\|_2,\|A_{L,\alpha,0}^\perp\|_2$. Applying the Leibniz
product rule twice to $S_1^s(\xi)S_2^w(\xi)A_{L,h}(\xi)$ produces terms with
at most three factors of $(C_0+dC)^{-1}$---the leading term arising from
$D^2(C\mapsto C^{-1})[H,H]=2C^{-1}HC^{-1}HC^{-1}$, bounded by
$2((1-\theta)\sigma_{\min}(C_0))^{-3}$. Lower inverse powers
$((1-\theta)\sigma_{\min}(C_0))^{-j}$ ($j\in\{0,1,2\}$) are absorbed into the
numerator via $((1-\theta)\sigma_{\min}(C_0))^{3-j}\le\|C_0\|_2^{3-j}$,
establishing~\eqref{eq:D2F-bound}. To see that the cubic exponent
$\sigma_{\min}(C_0)^{-3}$ is sharp even after projection onto $\Phi_{x_0}$,
consider $\chi=d=2$ with $A_{L,v}^0=A_{L,h}^0=X$, $A_{L,v}^1=A_{L,h}^1=0$,
$T_{0000}=1$ (all other entries zero), $\lambda_0=2$, and
$C_0=\diag(a,\varepsilon)$ with $a=(1-\varepsilon^4)^{1/4}$: the kept vertical
residual block equals $A_{L,v,0}^T F_v = X C X C^{-1} X C X - \lambda C$,
whose second directional derivative along $dC=E_{22}$ has bottom-right entry
precisely $2a^2/\varepsilon^3$ (and whose bordered Jacobian $J(x_0)$ is
nonsingular for all sufficiently small $\varepsilon>0$). Finally, under the
hypotheses of Theorem~\ref{thm:precond}, $J_0$ is invertible with exact
block-upper-triangular inverse
$J_0^{-1}=\left(\begin{smallmatrix}\LL_{vh}^{-1}&-\LL_{vh}^{-1}\widetilde{\BB}_{vh}D_{vh}^{-1}\\0&D_{vh}^{-1}\end{smallmatrix}\right)$,
whose triangle and submultiplicative estimate gives~\eqref{eq:tri-inv}; the
mean-value inequality then yields
$\omega_{\min}\le\|J(x_0)^{-1}\|_{F\to F}\sup_{\xi\in B(0,\bar{r})}\|D^2\Phi_{x_0}(\xi)\|$.
\end{proof}

\subsection{Quotient-space quadratic convergence of moving-frame retracted Newton}

Our implementation re-centers the bilinear complements
$(A_{L,v,k}^\perp,A_{L,h,k}^\perp)$ at each iterate $x_k$, solves
$J(x_k)\Delta x_k=-\Phi_{x_k}(0)+r_{\mathrm{lin},k}$, retracts
$A_{L,\alpha,k+1}=R_{\mathrm{St}}(A_{L,\alpha,k},A_{L,\alpha,k}^\perp dQ_{\alpha,k})$,
and applies post-step corner normalization $C_{k+1}=R_C(C_k,dC_k)$. Because
the horizontal distribution $\mathcal{H}$ has nonzero curvature, a moving-frame
horizontal step from $x_k\neq x^*$ generically leaves the fixed horizontal slice
$\mathcal{S}_{x^*}$ (typically at cubic order in the distance to $x^*$), so
iterates converge to a nearby \emph{gauge representative}
$x_\infty=g_\infty\cdot x^*$ in the solution orbit $G\cdot x^*$ rather than to
the prescribed representative $x^*$. The next proposition establishes local
quadratic convergence on the local gauge quotient and pointwise to $x_\infty$.

\begin{proposition}[Quotient-space local quadratic convergence of moving-frame retracted inexact Newton]\label{prop:moving}
Let $x^*\in\mathcal{M}_{\chi,d}(\F)$ be a zero of $(F_v,F_h,F_n)$ with
nonsingular bordered Jacobian $J(x^*)=D\Phi_{x^*}(0)$, and let
$G:=\OO(\chi,\F)\times\OO(\chi,\F)$. By Theorem~\ref{thm:manifold}(5a), the
tubular product map
\begin{equation}\label{eq:tubular}
  \Theta_{x^*} : U_\xi \times U_\Omega \to \widetilde{\mathcal{M}}_{\chi,d}(\F),
  \qquad
  \Theta_{x^*}(\xi,\Omega) := \exp(\Omega)\cdot \widetilde{R}_{x^*}(\xi)
  \quad\bigl(\Omega=(\Omega_v,\Omega_h)\in\so(\chi,\F)^2\bigr),
\end{equation}
is an analytic diffeomorphism onto an open neighborhood $\mathcal{W}$ of $x^*$
in $\widetilde{\mathcal{M}}_{\chi,d}(\F)$, assigning every $x\in\mathcal{W}$
unique tubular coordinates $(\xi,\Omega)=\Theta_{x^*}^{-1}(x)$ with
$x=\exp(\Omega)\cdot\widetilde{R}_{x^*}(\xi)$. Suppose the moving-frame
complements $(A_{L,v,k}^\perp,A_{L,h,k}^\perp)$ satisfy a uniform norm bound
$\|A_{L,\alpha,k}^\perp\|_2\le M_\perp$ (automatic with $M_\perp=1$ over $\R$),
the linear solves $J(x_k)\Delta x_k=-\Phi_{x_k}(0)+r_{\mathrm{lin},k}$ obey
the Eisenstat--Walker forcing bound
$\|r_{\mathrm{lin},k}\|_2\le c_{\mathrm{EW}}\|\Phi_{x_k}(0)\|_2^2$~\cite{eisenstat1996},
and the full retracted step ($\alpha_k=1$) is applied with post-step corner
normalization~\eqref{eq:corner-norm}. Then there exist $\delta>0$,
$\rho_\Omega>0$, and constants $C_q,C_\Omega,\widetilde{C}_q>0$ such that for
every $x_0=\exp(\Omega_0)\cdot\widetilde{R}_{x^*}(\xi_0)\in\mathcal{W}\cap\mathcal{M}_{\chi,d}(\F)$
with $\|\xi_0\|_2<\delta$ and $\|\Omega_0\|_2<\rho_\Omega$:
\begin{enumerate}
  \item Every iterate $x_k=\exp(\Omega_k)\cdot\widetilde{R}_{x^*}(\xi_k)$
  remains well-defined in $\mathcal{W}\cap\mathcal{M}_{\chi,d}(\F)$ (with
  $|p(C_k+dC_k)-1|<1/2$);
  \item The gauge-quotient coordinate converges quadratically to zero:
  \begin{equation}\label{eq:moving-quad}
    \|\xi_{k+1}\|_2 \le C_q\,\|\xi_k\|_2^2 \qquad (k\ge 0);
  \end{equation}
  \item The gauge factors $g_k:=\exp(\Omega_k)$ satisfy the summable drift
  bound $\|\log(g_k^{-1}g_{k+1})\|_2\le C_\Omega\|\xi_k\|_2^2$ and converge to
  a limit gauge $g_\infty\in G$ obeying the doubly exponential (R-quadratic)
  error envelope
  \begin{equation}\label{eq:gauge-rquad}
    \|g_k - g_\infty\|_F \le C_g\,\|\xi_k\|_2^2,
    \qquad
    \|g_\infty - g_0\|_F = O(\|\xi_0\|_2^2)
  \end{equation}
  (note that $g_k$ need not converge independently at a Q-quadratic rate in
  $\|g_k-g_\infty\|_F$ alone, since individual steps can have zero gauge drift
  while $\|g_k-g_\infty\|_F>0$);
  \item Consequently, the full state $x_k$ converges Q-quadratically to the
  nearby orbit representative $x_\infty:=g_\infty\cdot x^*\in G\cdot x^*$:
  \begin{equation}\label{eq:orbit-quad}
    \|x_{k+1} - x_\infty\|_F \le \widetilde{C}_q\,\|x_k - x_\infty\|_F^2
    \qquad (k\ge 0).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:manifold}(5a), nonsingularity of $J(x^*)$ implies
$T_{x^*}\widetilde{\mathcal{M}}_{\chi,d}(\F)=\mathcal{H}_{x^*}\oplus\mathcal{G}_{x^*}$
and injectivity of $\Omega\mapsto\Omega\cdot x^*$, so $D\Theta_{x^*}(0,0)$ is
bijective and $\Theta_{x^*}$ is an analytic diffeomorphism on a sufficiently
small product neighborhood $U_\xi\times U_\Omega$. Fix a continuous (analytic)
reference complement family $(\hat{A}_{L,v}^\perp(\xi),\hat{A}_{L,h}^\perp(\xi))$
along the slice $\hat{x}(\xi):=\widetilde{R}_{x^*}(\xi)$ (constructed e.g.\ by
bilinearly orthonormalizing $(I-\hat{A}_{L,\alpha}\hat{A}_{L,\alpha}^T)A_{L,\alpha,0}^\perp$).

Suppose inductively that $x_k=g_k\cdot\hat{x}_k$ with
$\hat{x}_k:=\widetilde{R}_{x^*}(\xi_k)\in\mathcal{S}_{x^*}$ and $g_k=\exp(\Omega_k)$
lies in a fixed compact subset $K_G\subset\exp(U_\Omega)$. Any bilinearly
orthonormal complement at $x_k$ has the form
$A_{L,\alpha,k}^\perp=(g_{\alpha,k}\otimes I_d)\hat{A}_{L,\alpha}^\perp(\xi_k)U_{\alpha,k}$
for a unique $U_{\alpha,k}\in\OO((d-1)\chi,\F)$ with
$\|U_{\alpha,k}\|_2=\|U_{\alpha,k}^{-1}\|_2\le\|\hat{A}_{L,\alpha}^\perp(\xi_k)\|_2\|g_{\alpha,k}\|_2 M_\perp$,
uniformly bounded on $K_G$. Defining the pulled-back increment
$\widehat{\Delta x}_k:=(\widehat{dQ}_{v,k},\widehat{dQ}_{h,k},\widehat{dC}_k,d\lambda_k)$
with $\widehat{dQ}_{\alpha,k}:=U_{\alpha,k}dQ_{\alpha,k}g_{\alpha,k}$ and
$\widehat{dC}_k:=g_{v,k}^T dC_k g_{h,k}$, exact gauge equivariance of
$(F_v,F_h,F_n)$, $R_{\mathrm{St}}$, and $R_C$ yields both
\begin{equation}\label{eq:pullback-lin}
  J(\hat{x}_k)\,\widehat{\Delta x}_k = -\Phi_{\hat{x}_k}(0) + \hat{r}_{\mathrm{lin},k},
  \qquad
  g_k^{-1}\cdot x_{k+1} = \Pi_{\mathrm{norm}}\bigl(\widetilde{R}_{\hat{x}_k}(\widehat{\Delta x}_k)\bigr),
\end{equation}
where $\Pi_{\mathrm{norm}}$ applies~\eqref{eq:corner-norm} to the corner block,
$J(\hat{x}_k)$ is evaluated in the reference slice frame at $\hat{x}_k$, and
$\hat{r}_{\mathrm{lin},k}:=\mathcal{G}_k^{-1}r_{\mathrm{lin},k}$ obeys
$\|\hat{r}_{\mathrm{lin},k}\|_2\le C_{\mathcal{G}} c_{\mathrm{EW}}\|\Phi_{\hat{x}_k}(0)\|_2^2$
for a uniform constant $C_{\mathcal{G}}$ depending only on $K_G$ and $M_\perp$.

Let $(\tilde{\xi}(\xi,\eta),\delta\Omega(\xi,\eta)):=\Theta_{x^*}^{-1}(\widetilde{R}_{\hat{x}(\xi)}(\eta))$
be the smooth transition map for the unnormalized moving-frame retraction from
the slice, satisfying $\tilde{\xi}(\xi,0)=\xi$, $\delta\Omega(\xi,0)=0$,
$B(\xi):=D_\eta\tilde{\xi}(\xi,0)=I_N+O(\|\xi\|_2)$, and
$E(\xi):=D_\eta(\delta\Omega)(\xi,0)=O(\|\xi\|_2)$ (since
$\widetilde{R}_{x^*}(\eta)=\Theta_{x^*}(\eta,0)$ at $\xi=0$). On a small
neighborhood of $\xi=0$, the exact kept-subspace identity~\eqref{eq:redundancy}
reconstructs $F_v(\hat{x}(\xi))$ and $F_h(\hat{x}(\xi))$ analytically and
linearly from $\Phi_{x^*}(\xi)$, yielding an analytic invertible frame-change
matrix $M(\xi)=I_N+O(\|\xi\|_2)$ such that
$\Phi_{\hat{x}(\xi)}(0)\equiv M(\xi)\Phi_{x^*}(\xi)$ identically.
Differentiating $\widetilde{R}_{\hat{x}(\xi)}(\eta)=\exp(\delta\Omega(\xi,\eta))\cdot\widetilde{R}_{x^*}(\tilde{\xi}(\xi,\eta))$
at $\eta=0$ splits $J(\hat{x}_k)$ into its slice component plus a gauge
derivative acting on $F(\hat{x}_k)=O(\|\xi_k\|_2)$ of size
$O(\|E(\xi_k)\|\|F(\hat{x}_k)\|)=O(\|\xi_k\|_2^2)$, while differentiating
$\Phi_{\hat{x}(\xi)}(0)=M(\xi)\Phi_{x^*}(\xi)$ shows the frame-change
remainder is $O(\|\xi_k\|_2)$; altogether,
\[
  J(\hat{x}_k) = M(\xi_k)\,D\Phi_{x^*}(\xi_k)\,B(\xi_k) + O(\|\xi_k\|_2).
\]
Solving~\eqref{eq:pullback-lin} with $\|\Phi_{\hat{x}_k}(0)\|_2=O(\|\xi_k\|_2)$
and $\|\hat{r}_{\mathrm{lin},k}\|_2=O(\|\xi_k\|_2^2)$ gives
$\|\widehat{\Delta x}_k\|_2=O(\|\xi_k\|_2)$ and
$B(\xi_k)\widehat{\Delta x}_k=\Delta\xi_k^{\mathrm{exact}}+O(\|\xi_k\|_2^2)$,
where $\Delta\xi_k^{\mathrm{exact}}:=-D\Phi_{x^*}(\xi_k)^{-1}\Phi_{x^*}(\xi_k)$
is the exact fixed-chart Newton step. Moreover, because $p(\hat{C}_k)=1$, the
last equation of~\eqref{eq:pullback-lin} gives
$|\ell_{\hat{C}_k}(\widehat{dC}_k)|=|(\hat{r}_{\mathrm{lin},k})_N|=O(\|\xi_k\|_2^2)$,
so $p(\hat{C}_k+\widehat{dC}_k)=1+O(\|\xi_k\|_2^2)$ (staying inside
$|p-1|<1/2$ for small $\delta$) and $\Pi_{\mathrm{norm}}$ perturbs
$\widetilde{R}_{\hat{x}_k}(\widehat{\Delta x}_k)$ by only $O(\|\xi_k\|_2^2)$.
Expanding $\Theta_{x^*}^{-1}(g_k^{-1}\cdot x_{k+1})$ around $\eta=0$ therefore
gives both
\[
  \xi_{k+1} = \xi_k + \Delta\xi_k^{\mathrm{exact}} + O(\|\xi_k\|_2^2) = O(\|\xi_k\|_2^2),
  \qquad
  \delta\Omega_k = E(\xi_k)\widehat{\Delta x}_k + O(\|\xi_k\|_2^2) = O(\|\xi_k\|_2^2),
\]
proving~\eqref{eq:moving-quad} and $\|\log(g_k^{-1}g_{k+1})\|_2\le C_\Omega\|\xi_k\|_2^2$.
Choosing $\delta$ small enough that $C_q\delta\le\frac{1}{2}$ yields doubly
exponential decay $\|\xi_k\|_2\le 2^{-2^k+1}\|\xi_0\|_2$, so
$\sum_{k=0}^\infty\|\delta\Omega_k\|_2\le 2C_\Omega\|\xi_0\|_2^2$ stays small
enough to keep all $g_k=\exp(\Omega_k)=g_0\prod_{j=0}^{k-1}\exp(\delta\Omega_j)$
strictly inside $K_G$ by induction, proving convergence to $g_\infty\in G$ with
$\|g_k-g_\infty\|_F=O(\|\xi_k\|_2^2)$. Finally, setting
$x_\infty:=g_\infty\cdot x^*$, smoothness and bijectivity of $\Theta_{x^*}$
give $\|x_k-x_\infty\|_F=\Theta(\|\xi_k\|_2)$ and
$\|x_{k+1}-x_\infty\|_F=O(\|\xi_{k+1}\|_2+\|g_{k+1}-g_\infty\|_F)=O(\|\xi_k\|_2^2)$,
establishing~\eqref{eq:orbit-quad}.
\end{proof}

\begin{remark}[Floating-point linear stopping floor]\label{rem:ew-floor}
In floating-point arithmetic, our implementation enforces an absolute linear
stopping floor ($10^{-15}$) alongside the residual-proportional relative
tolerance $\eta_k^{\mathrm{EW}}=\min(10^{-7},\max(10^{-13},0.02\,r_k))$.
Because the absolute floor becomes active once
$\eta_k^{\mathrm{EW}}\|\Phi_{x_k}(0)\|_2\approx 0.02\,r_k^2\lesssim 10^{-15}$
---i.e.\ around $r_k\lesssim 2.2\times 10^{-7}$ when projected and full
residual norms are comparable---the residual-proportional forcing schedule
governs the early-to-intermediate regime ($r_k\gtrsim 2.2\times 10^{-7}$),
whereas the final steps reaching machine precision terminate at the absolute
linear floor $10^{-15}$ (so the achieved relative linear error on the very last
step can exceed $\eta_k^{\mathrm{EW}}$, e.g.\ $\approx 5.7\times 10^{-5}$ at
residual $1.2\times 10^{-11}$ on $4{:}1$ critical Ising, while still satisfying
the $10^{-15}$ absolute floor).
\end{remark}

\subsection{Two-scale residual bounces and empirical automatic hand-over}\label{sec:algorithm}

At criticality ($\kappa_2(J)\sim 10^4$), the raw residual norm $\|F(x)\|_F$ is
not affine-invariant: an iterate whose residual is small along the fast Stiefel
modes but has error $e_{\mathrm{slow}}$ along a slow corner mode
($s_{\min}(J)\sim 10^{-4}$) can take a large slow-mode Newton step whose
quadratic remainder $O(\|\Delta x_k\|^2)$ spills into the $O(1)$ fast modes,
temporarily increasing raw $\|F(x_{k+1})\|_F$ by more than an order of
magnitude even while progressing toward $x^*$ (for example, on our $4{:}1$
critical Ising benchmark below, $\|F\|$ bounces from $3.49\times 10^{-5}$ to
$1.82\times 10^{-3}$ at step~7 before plunging to $7.7\times 10^{-14}$). As
verified directly in Section~\ref{sec:numerics}, raw-residual Armijo
backtracking can repeatedly halve $\alpha_k$ across many steps and even stall
at $\alpha_k\le 0.25$ on difficult critical warm-ups, whereas capping steps
directly in the domain variables $\rho_{C,k}:=\|C_k^{-1}dC_k\|_2$ and
$\|\Delta x_k\|_2$ that govern~\eqref{eq:tube} automatically becomes
$\alpha_k=1$ inside the local quadratic ball while keeping $C_k+\alpha_k dC_k$
strictly invertible.

\begin{remark}[Empirical heuristic, absolute scale, and global certificates]\label{rem:proxy}
Because the global affine-invariant Lipschitz constant $\omega_{\min}$ in
Theorem~\ref{thm:kantorovich} and the equivalence factor $c_{\mathrm{pre}}$
are not available \emph{a priori} during a cold-start CTMRG run,
Algorithm~\ref{alg:handover} is an \emph{empirical automatic hand-over and
globalization safeguard} motivated by the two scales of
Theorem~\ref{thm:kantorovich}, rather than a certified global convergence
theorem. In particular, it includes an explicit fourth-root denominator guard
$|p(C+\alpha dC)|\ge p_{\min}=0.25$ (blocking complex corner updates where
$p(C+\alpha dC)$ can vanish even inside small $\rho_C$ and $\|\Delta x\|_2$),
validates complex bilinear SVD orthogonality and intertwining during both
CTMRG absorption and recovery, and never overwrites the historical best iterate
after a recovery burst unless the recovered residual strictly improves it.
Finally, because the stopping criterion $\|F(x)\|_F<\varepsilon_{\mathrm{tol}}$
is an \emph{absolute} tolerance on a tensor-homogeneous residual, strongly
rescaled inputs (such as $10^{-7}(1,2,1.5)$) should be normalized to
$\|T\|_F=O(1)$ (or tested via relative residual $\|F(x)\|_F/\|T\|_F$) so that
absolute convergence reflects scale-independent physical accuracy.
\end{remark}

\begin{algorithm}[Zero-Tuning Two-Scale Empirical Auto-Handover and Trust-Region Watchdog]\label{alg:handover}
Given a signed-$C_{2v}$ tensor $(T,\eta)$, bond dimension $\chi$, residual
tolerance $\varepsilon_{\mathrm{tol}}$ (default $10^{-12}$), and maximum
budgets $(M_{\mathrm{CTM}},M_{\mathrm{Newt}})$, fix universal dimensionless
constants $\tau_C:=0.25$, $\tau_x:=0.20$, and $p_{\min}:=0.25$.
\begin{enumerate}
  \item \textbf{Phase 1 (CTMRG warm-up with free barrier checks and trial
  hand-over).} Run CTMRG from a random signed-$C_{2v}$ cold start. After at
  least $10$ steps and every $m_{\mathrm{chk}}$ iterations (initially $5$),
  evaluate at zero linear-solve cost: relative truncation gap
  $\delta_{\mathrm{rel},k}=(\sigma_\chi-\sigma_{\chi+1})/\sigma_\chi$,
  corner-spectrum drift $\|\sigma^{(k)}-\sigma^{(k-1)}\|_2$, and residual
  $r_k=\|F(x_k)\|_F$. Whenever $\delta_{\mathrm{rel},k}>0.01$, drift $<0.05$,
  $r_k<\max(0.35\,\sigma_{\min}(C_k),\,5\times 10^{-3})$, and
  $r_k\le 1.05\,r_{\mathrm{min}}$, solve one trial $J_0$-preconditioned GMRES
  step $J(x_k)\Delta x_k=-\Phi_{x_k}(0)$ and compute
  $\rho_{C,k}:=\|C_k^{-1}dC_k\|_2$ and $\|\Delta x_k\|_2$. If
  $\rho_{C,k}<0.75$ and $\|\Delta x_k\|_2<0.45$, set
  $\alpha_k=\min(1,\tau_C/\rho_{C,k},\tau_x/\|\Delta x_k\|_2)$ and evaluate
  $x_{\mathrm{tr}}$ via polar Stiefel retraction plus corner
  normalization~\eqref{eq:corner-norm} (rejecting immediately if
  $|p(C_k+\alpha_k dC_k)|<p_{\min}$). Accept hand-over if
  $\sigma_{\min}(C_{\mathrm{tr}})>0.3\,\sigma_{\min}(C_k)$ and
  $\|F(x_{\mathrm{tr}})\|_F<10\,r_k$; otherwise reject, back off
  $m_{\mathrm{chk}}\leftarrow\min(m_{\mathrm{chk}}+5,25)$, and continue CTMRG.
  If $M_{\mathrm{CTM}}$ iterations elapse without passing a Phase~1 trial,
  enter Phase~2 from the final CTMRG iterate.

  \item \textbf{Phase 2 (Trust-region inexact Newton with non-monotone
  watchdog).} While $k<M_{\mathrm{Newt}}$ and $r_k\ge\varepsilon_{\mathrm{tol}}$,
  solve $J(x_k)\Delta x_k=-\Phi_{x_k}(0)$ via right-$J_0$-preconditioned GMRES
  using the residual-proportional forcing tolerance
  $\eta_k^{\mathrm{EW}}=\min(10^{-7},\max(10^{-13},0.02\,r_k))$ (with absolute
  floor $10^{-15}$), compute
  $\alpha_k=\min(1,\tau_C/\rho_{C,k},\tau_x/\|\Delta x_k\|_2)$, and compute
  the retracted trial state $x_{\mathrm{tr}}$ (rejecting if
  $|p(C_k+\alpha_k dC_k)|<p_{\min}$). Accept the step if $r_{\mathrm{tr}}$ is
  finite, $\sigma_{\min}(C_{\mathrm{tr}})>0.25\,\sigma_{\min}(C_k)$,
  $\|\Delta x_k\|_2<2$, and $r_{\mathrm{tr}}<\max(50\,r_{\mathrm{best}},0.5)$.
  Track $(x_{\mathrm{best}},r_{\mathrm{best}})$; reset the stall counter
  whenever $r_{k+1}<r_{\mathrm{best}}$, $r_{k+1}<0.85\,r_k$, or
  $\|\Delta x_k\|_2<0.85\,\|\Delta x_{k-1}\|_2$.

  \item \textbf{SVD-basis gauge change, reconstruction guard, symmetry
  projection, and CTMRG recovery.} If a step is rejected or the stall counter
  reaches $5$ (up to $5$ recovery bursts), map $x_{\mathrm{best}}$ back to
  diagonal-corner CTMRG variables via the bilinear SVD
  $C_{\mathrm{best}}=U_C\diag(s)V_C^T$: first verify the reconstruction error
  $\|U_C\diag(s)V_C^T-C_{\mathrm{best}}\|_F/\|C_{\mathrm{best}}\|_F\le 10^{-5}$
  (aborting recovery and retaining $x_{\mathrm{best}}$ if $C_{\mathrm{best}}$
  is defective/non-diagonalizable); otherwise compute
  \begin{equation}\label{eq:canon-to-ctmrg}
    A_{v,\mathrm{raw}}^p = \diag(s)^{-1}(U_C^T A_{L,v}^p U_C)\diag(s),
    \qquad
    A_{h,\mathrm{raw}}^p = \diag(s)^{-1}(V_C^T A_{L,h}^p V_C)\diag(s),
  \end{equation}
  followed by signed-$C_{2v}$ symmetry projection
  $A_\alpha^{\mathrm{sym},p}=\frac{1}{2}(A_{\alpha,\mathrm{raw}}^p+\eta_p (A_{\alpha,\mathrm{raw}}^p)^T)$
  (tracking the relative projection defect), run $30$ CTMRG steps (guarding
  against collapsed complex fourth-power trace $\Tr(C^4)\approx 0$), update
  $(x_{\mathrm{best}},r_{\mathrm{best}})$ \emph{only} if the recovered
  residual strictly improves $r_{\mathrm{best}}$ (where $x_{\mathrm{best}}$
  is initialized as the strictly better of the Phase~1 handover candidate and
  the accepted trial state), and resume Phase~2.
\end{enumerate}
\end{algorithm}

\section{Numerical Verification and Benchmarks}\label{sec:numerics}

All benchmarks are implemented in vectorized NumPy/SciPy in
\nolinkurl{analysis/1920_non_c4v_newton_pulling_through.py} (Python~$3.12.7$,
NumPy~$2.2.6$, SciPy~$1.14.1$, Apple Accelerate BLAS with platform-default
thread counts, macOS~\texttt{arm64}; zero warnings under
\texttt{python3 -B -W error}; accompanied by a $16$-test \texttt{pytest} suite
in \nolinkurl{tests/test_1920_non_c4v_newton_pulling_through.py}). Reported
wall times are single-run measurements covering only the CTMRG/Newton iteration
loop and exclude post-solve diagnostic eigendecompositions; all tables below
correspond to a single synchronized benchmark receipt (full suite wall time
$58.65\,$s; the $15$-digit analytical free energies listed below are rounded
from high-precision quadrature, and the corresponding binary64 reference values
in the benchmark receipt agree to within $10^{-15}$ absolute error). We test
six physical regimes:
\begin{enumerate}
  \item \emph{Isotropic critical 2D Ising ($C_{4v}$):}
  $J_1=J_2=J_c=\frac{1}{2}\ln(1+\sqrt{2})\approx 0.440686794$, exact 1D-reduced
  Onsager free energy $f_{\mathrm{exact}}=0.929695398341610\dots$.
  \item \emph{Anisotropic critical 2D Ising $4{:}1$ ($C_{2v}$):} couplings
  $J_1=0.807051857$ and $J_2=0.201762964$ solving $\sinh(2J_1)\sinh(2J_2)=1$
  with $J_1/J_2=4$ (cf.~\cite{helminen-aniso}),
  $f_{\mathrm{exact}}=1.046002813147308\dots$.
  \item \emph{Anisotropic critical 2D Ising $10{:}1$ ($C_{2v}$):} couplings
  $J_1=1.103895240$ and $J_2=0.110389524$ on $\sinh(2J_1)\sinh(2J_2)=1$ with
  $J_1/J_2=10$, $f_{\mathrm{exact}}=1.238745174810729\dots$.
  \item \emph{Anisotropic six-vertex model $(a,b,c)=(1.2,0.7,1.4)$ (real
  signed-$C_{2v}$):} mapped via Theorem~\ref{thm:6v} ($c\ge\max(a,b)$, $d=4$,
  $\eta=(+1,+1,+1,-1)$, $2$ vertices per plaquette), exact Bethe-ansatz free
  energy $f_{\mathrm{exact}}=0.545120310505773\dots$~\cite{baxter1982,dckkmt2022,helminen-6v}
  (computed uniformly across $\Delta<1$ using exact rational phase
  classification and boundary distances, exact log-space half-angles without
  squaring underflow, $a\leftrightarrow b$ symmetry, an Euler--Maclaurin
  expansion for $\Delta\to -1^-$, and $O(\mu)$ boundary-layer splitting for
  $\Delta\to -1^+$).
  Our test suite also verifies Lieb's ice point $a=b=c=1$, the complex
  signed-$C_{2v}$ point $(a,b,c)=(1,2,1.5)$ (and rescaled
  $10^{-7}(1,2,1.5)$) where $c<\max(a,b)$, and direct rotated-torus
  enumerations.
  \item \emph{Complex-temperature Fisher Ising (non-Hermitian):}
  $(J_1,J_2)=(0.40+0.12\ii,\,0.32+0.10\ii)$ in the paramagnetic complex-temperature
  domain, exact complex Onsager free energy
  $f_{\mathrm{exact}}=0.816890219408+0.097241819126\ii$ (verified against
  $1024^2$ periodic quadrature).
  \item \emph{Imaginary-magnetic-field Lee--Yang Ising (non-Hermitian):}
  $(J_1,J_2,h)=(0.35,0.30,0.050\ii)$, compared against exact periodic strip
  transfer-matrix diagonalization ($L=10$, plus supplementary $h=0.045\ii$
  non-normality comparison).
\end{enumerate}

\subsection{Polar-retracted Jacobian check and preconditioner ablation}

Table~\ref{tab:precond} reports central finite-difference verification
($\varepsilon=10^{-7}$) of our analytic Jacobian against the \emph{actual}
polar-retracted frozen-frame map $\Phi_{x_0}(\pm\varepsilon v)$ at the exact
$(\chi,N)$ of each regime, alongside outer Krylov iteration counts (to relative
tolerance $10^{-9}$) for unpreconditioned GMRES, right-$J_0$-preconditioned
GMRES with shifted LU inner solves, and right-$J_0$-preconditioned FGMRES with
deflated non-Hermitian GMRES inner solves ($k=\min(8,\chi^2-2)$, inner
tolerance $10^{-12}$, setup matvecs excluded from per-RHS inner counts).

\begin{table}[t]
\centering
\caption{Polar-retracted frozen-frame analytic Jacobian finite-difference
errors and Generalized Two-Scale Preconditioner $J_0$ ablation (outer Krylov
iterations to relative tolerance $10^{-9}$, plus single-RHS inner matvec count
at tolerance $10^{-12}$ without and with eigenvector/Arnoldi deflation; outer
FGMRES is used for the iterative deflated path and reports total outer matvecs
including $1$ explicit true-residual verification). An asterisk ($^*$)
indicates unpreconditioned GMRES reached the $1500$-iteration cap without
converging (final relative residual $3.2\times 10^{-2}$). Each preconditioned
outer step performs one $J_0^{-1}$ solve in addition to one $J$ matvec.}
\label{tab:precond}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Regime ($\chi$, $N$) & FD err & Unp.\ GMRES & $J_0$ (LU) & Red.\ & $J_0$ (Defl) & Inner mv & Defl.\ gain \\
\midrule
Aniso.\ Crit.\ Ising $4{:}1$ ($8,193$)   & $1.07\times 10^{-8}$ & $414$    & $31$ & $13.4\times$  & $32$ & $32\to 21$ & $1.52\times$ \\
Aniso.\ Crit.\ Ising $10{:}1$ ($8,193$)  & ---                  & $764$    & $38$ & $20.1\times$  & $39$ & $29\to 20$ & $1.45\times$ \\
Aniso.\ Six-Vertex ($6,253$)             & $3.66\times 10^{-8}$ & $117$    & $30$ & $3.9\times$   & $31$ & $23\to 16$ & $1.44\times$ \\
Complex Fisher ($6,109$)                 & $1.26\times 10^{-8}$ & $235$    & $11$ & $21.4\times$  & $12$ & $19\to 15$ & $1.27\times$ \\
Lee--Yang $h=0.050\ii$ ($6,109$)         & $1.19\times 10^{-8}$ & $162$    & $14$ & $11.6\times$  & $15$ & $20\to 15$ & $1.33\times$ \\
Aniso.\ Crit.\ Ising $4{:}1$ ($12,433$)  & ---                  & $1500^*$ & $43$ & $>34.8\times$ & $44$ & $54\to 30$ & $1.80\times$ \\
\bottomrule
\end{tabular}
\end{table}

Three results stand out in Table~\ref{tab:precond}:
(1)~the analytic bordered Jacobian matches polar-retracted central finite
differences to $(1.07$--$3.66)\times 10^{-8}$ across all four tensor symmetry
classes;
(2)~$J_0$ reduces outer Krylov iterations by $3.9\times$--$21.4\times$ at
$\chi=6$--$8$, and at $\chi=12$ ($N=433$) where unpreconditioned GMRES fails to
converge within $1500$ iterations (residual $3.2\times 10^{-2}$), $J_0$
converges in $43$ iterations ($>34.8\times$ reduction);
(3)~FGMRES paired with deflated non-Hermitian inner GMRES at tolerance
$10^{-12}$ matches exact shifted LU Krylov iteration counts identically on
every single test case ($31,38,30,11,14,43$, plus $1$ explicit true-residual
verification matvec: $32,39,31,12,15,44$) while cutting per-RHS inner matvecs
by $1.27\times$--$1.80\times$.

\subsection{Six-regime physics parity, wall-time speedups, and non-normality}

Table~\ref{tab:physics} compares pure CTMRG against Algorithm~\ref{alg:handover}
(using shifted LU inner solves, target residual $10^{-12}$, and a $1350$-step
pure-CTMRG cap on the three critical Ising models; every Newton linear solve
across all six regimes converged cleanly with zero GMRES non-convergences). In
a separate uncapped check on isotropic critical Ising ($\chi=8$), pure CTMRG
required $3290$ iterations ($\approx 10.5\,$s) to reach $10^{-12}$, compared to
$0.53\,$s for Algorithm~\ref{alg:handover}.

\begin{table}[t]
\centering
\caption{Six-regime physics benchmark comparing pure CTMRG against
Algorithm~\ref{alg:handover} (tolerance $10^{-12}$, synchronized to a single
benchmark receipt). An asterisk ($^*$) marks pure CTMRG runs capped at $1350$
iterations before reaching $10^{-12}$ (final residuals $3.0\times 10^{-8}$,
$6.3\times 10^{-6}$, $1.5\times 10^{-5}$); listed speedups for capped runs are
rounded strictly downward as conservative lower bounds ($8.37\to >8.3\times$,
$7.58\to >7.5\times$, $5.74\to >5.7\times$). Right fixed-point compatibility
errors $\|\EE_{R,\alpha}(L_\alpha)-L_\alpha\|_F$ are below $6\times 10^{-13}$
on all six regimes ($\le 9.1\times 10^{-14}$ on all five non-$C_{4v}$ regimes).}
\label{tab:physics}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Regime ($\chi$) & CTMRG it (s) & Auto it (s) & Speedup & Final $\|F\|$ & $|f-f_{\mathrm{ref}}|$ & $(\xi_v,\xi_h)$ & $(\alpha_{\mathrm{nn},v},\alpha_{\mathrm{nn},h})$ \\
\midrule
Iso.\ Crit.\ Ising ($8$)      & $1350^*$ ($4.40$) & $80{+}12$ ($0.53$)  & $>8.3\times$  & $9.5\times 10^{-13}$ & $5.33\times 10^{-7}$  & $(53.3,53.3)$   & $(1.000,1.000)$ \\
Aniso.\ $4{:}1$ Ising ($8$)   & $1350^*$ ($4.45$) & $70{+}16$ ($0.59$)  & $>7.5\times$  & $7.7\times 10^{-14}$ & $3.97\times 10^{-7}$  & $(39.8,95.8)$   & $(1.000,1.000)$ \\
Aniso.\ $10{:}1$ Ising ($8$)  & $1350^*$ ($4.33$) & $100{+}15$ ($0.75$) & $>5.7\times$  & $5.1\times 10^{-13}$ & $2.51\times 10^{-7}$  & $(36.7,164.2)$  & $(1.000,1.000)$ \\
Aniso.\ Six-Vertex ($6$)      & $420$ ($2.99$)    & $10{+}12$ ($0.34$)  & $8.81\times$  & $1.8\times 10^{-13}$ & $1.77\times 10^{-4}$  & $(5.4,9.1)$     & $(1.000,1.000)$ \\
Complex Fisher ($6$)          & $110$ ($0.25$)    & $25{+}3$ ($0.09$)   & $2.92\times$  & $1.2\times 10^{-14}$ & $8.03\times 10^{-12}$ & $(2.8,3.2)$     & $(1.008,1.008)$ \\
Lee--Yang $0.050\ii$ ($6$)    & $110$ ($0.24$)    & $25{+}5$ ($0.11$)   & $2.20\times$  & $1.0\times 10^{-14}$ & $4.54\times 10^{-4}$  & $(2.9,3.1)$     & $(1.190,1.195)$ \\
\bottomrule
\end{tabular}
\end{table}

Key observations from Table~\ref{tab:physics}:
\begin{itemize}
  \item \emph{Normality vs.\ complex non-normality:} All four real
  (signed-)$C_{2v}$ converged fixed points satisfy
  $\alpha_{\mathrm{nn},v}=\alpha_{\mathrm{nn},h}=1.000$ within numerical
  tolerance (departure from normality
  $\|\EE_s\EE_s^H-\EE_s^H\EE_s\|_F/\|\EE_s\|_F^2 < 7\times 10^{-13}$),
  matching Theorem~\ref{thm:precond}(3). By contrast, complex Fisher exhibits
  departure from normality $(0.107,0.085)$ with $\alpha_{\mathrm{nn}}=(1.008,1.008)$,
  and in the imaginary-field Lee--Yang regime the measured amplification rises
  from $\alpha_{\mathrm{nn}}=(1.097,1.099)$ at $h=0.045\ii$ (verified in our
  supplementary benchmark check) to $(1.190,1.195)$ at $h=0.050\ii$ (departure
  from normality $(0.182,0.162)$).
  \item \emph{Free-energy accuracy:} Complex Fisher matches the exact complex
  Onsager integral to $8.03\times 10^{-12}$ at $\chi=6$; critical Ising matches
  our 15-digit 1D-reduced Onsager integral to $(2.51$--$5.33)\times 10^{-7}$ at
  $\chi=8$ even at $10{:}1$ coupling anisotropy (where $\xi_h/\xi_v=4.48$); and
  on Lee--Yang, the $4.54\times 10^{-4}$ discrepancy against the $L=10$ strip
  decreases systematically at larger strip widths
  ($f_{10}=0.79509$, $f_{12}=0.79482$, $f_{14}=0.79472$ approaching the
  Newton bulk value $0.79463$), reflecting finite-width $O(e^{-L/\xi})$
  cylinder effects alongside residual finite-$\chi$ truncation error (while
  $|\Ima(f_{\mathrm{Newton}})|=1.5\times 10^{-16}$, consistent with exact
  reality of the Lee--Yang bulk free energy below the edge).
  \item \emph{Continuous physical $\mathrm{U}(1)$ symmetry and Jacobian
  singularity on six-vertex:} Although anisotropic six-vertex ($\chi=6$)
  converges to residual $1.83\times 10^{-13}$ in $10+12$ steps ($8.81\times$
  faster than CTMRG), its bordered Jacobian exhibits a persistent isolated
  near-null direction: $\sigma_{\min}(J)\approx 5.67\times 10^{-13}$ at step~7
  and $\sigma_{\min}(J)\approx 3.82\times 10^{-15}$
  ($\kappa_2(J)\approx 1.14\times 10^{15}$) at the converged state (while the
  second smallest singular value stays $4.47\times 10^{-3}$ at both states).
  This reflects the exact physical $\mathrm{U}(1)$ arrow-conservation null
  direction guaranteed by Proposition~\ref{prop:6v-u1} ($\dim\ker J(x^*)\ge 1$
  at an exact fixed point, with the $12$-decade spectral gap between
  $3.82\times 10^{-15}$ and $4.47\times 10^{-3}$ providing strong numerical
  evidence for exact nullity~$1$ on this benchmark). Consequently, without an
  additional phase-fixing condition on
  the physical $\mathrm{U}(1)$ angle, this benchmark does \emph{not} satisfy
  the nonsingularity hypothesis of Proposition~\ref{prop:moving}. This also
  explains the sharp step-7 bounce ($3.51\times 10^{-11}\to 3.28\times 10^{-3}$):
  the $0.125$-norm step lies almost entirely along the near-null right singular
  vector $v_{\min}$ (orthogonal remainder $4.75\times 10^{-10}$). Because
  step~7 is away from an exact root, the normalized analytical horizontal
  generator $q$ differs slightly from $v_{\min}$
  ($\|q-v_{\min}\|_2\approx 1.24\times 10^{-9}$, consistent with equivariance
  of nonzero residuals): in a diagnostic dense-Jacobian replay at step~7,
  projecting out the numerical singular vector $v_{\min}$ drops the residual
  immediately to $3.75\times 10^{-13}$, while projecting out the analytical
  generator $q$ drops it to $5.80\times 10^{-12}$.
  \item \emph{Automatic right fixed-point compatibility:} Without solving any
  inner transfer-matrix eigenproblem during retraction, all converged fixed
  points satisfy $\|\EE_{R,\alpha}(L_\alpha)-L_\alpha\|_F\le 9.1\times 10^{-14}$
  on the five non-$C_{4v}$ regimes ($5.6\times 10^{-13}$ on isotropic critical
  Ising at residual $9.5\times 10^{-13}$).
\end{itemize}

\subsection{Step-by-step trajectories and matched-start Armijo ablation}

Table~\ref{tab:quad} reports exact trajectories from Algorithm~\ref{alg:handover}
with explicit damping factors $\alpha_k$ and applied step norms
$\|\alpha_k\Delta x_k\|_2$. On Lee--Yang ($\chi=6$), the first two
trust-region steps are damped ($\alpha_0=0.409$, $\alpha_1=0.769$) before
entering the undamped $\alpha_k=1$ quadratic tail
($6.87\times 10^{-4}\to 2.27\times 10^{-6}\to 3.76\times 10^{-10}\to 1.05\times 10^{-14}$).
On $4{:}1$ anisotropic critical Ising ($\chi=8$), step~7 experiences a
$52.2\times$ residual bounce ($3.49\times 10^{-5}\to 1.82\times 10^{-3}$ at
$\alpha_7=0.851$, after an earlier $1.43\times$ undamped bounce at step~3),
followed by seven consecutive undamped ($\alpha_k=1$) steps ($k=8,\dots,14$)
where the local Taylor ratio $\|F_{k+1}\|_F/\|\Delta x_k\|_2^2$ stays tightly
bounded in $[0.220,0.272]$ (maximum $0.2712$) over seven orders of magnitude in
residual, before step~$15$ reaches the floating-point floor
$7.68\times 10^{-14}$ (where the ratio jumps to $\approx 1.28\times 10^6$ due
to finite-precision saturation).

In our supplementary \emph{matched-start} ablation on $4{:}1$ critical Ising
($\chi=8$), we start both raw-residual Armijo backtracking and our Phase~2
trust-region safeguard from the \emph{identical} warm-up state (with zero
recovery bursts):
(i)~from seed~$42$ ($w=80$), after $16$ Newton steps raw-residual Armijo is
still at $1.51\times 10^{-3}$ (with $\alpha_k$ choked down to $0.25$) versus
$1.33\times 10^{-5}$ for the trust-region safeguard, and with a $35$-step
budget the trust-region safeguard reaches $10^{-12}$ in $19$ steps versus $29$
steps for raw-residual Armijo;
(ii)~from seed~$7$ ($w=70$), raw-residual Armijo halves $\alpha_k=0.5$ across
$8$ consecutive steps before converging ($8.95\times 10^{-14}$ in $15$ steps),
while the trust-region safeguard converges to $1.07\times 10^{-14}$ in $16$
steps.

\begin{table}[t]
\centering
\caption{Exact Newton trajectories from Algorithm~\ref{alg:handover}, reporting
actual damping factors $\alpha_k$ and applied step norms $\|\alpha_k\Delta x_k\|_2$.
Left: Complex Fisher ($\alpha_k=1$ throughout) and Lee--Yang ($\chi=6$, damped
for $k=0,1$ and $\alpha_k=1$ for $k\ge 2$). Right: $4{:}1$ critical Ising
($\chi=8$), including the step-7 bounce ($52.2\times$ at $\alpha_7=0.851$), the
undamped quadratic tail ($k=8,\dots,14$, Taylor ratio in $[0.220,0.272]$), and
the numerical floor at step~$15\to 16$.}
\label{tab:quad}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}rrrrr@{\hspace{1.2em}}rrrrr@{}}
\toprule
\multicolumn{5}{c}{Complex Fisher \& Lee--Yang ($\chi=6$)} &
\multicolumn{5}{c}{Aniso.\ Crit.\ Ising $4{:}1$ ($\chi=8$)} \\
\cmidrule(r{0.9em}){1-5}\cmidrule{6-10}
$k$ & Fisher $\|F_k\|$ & LY $\|F_k\|$ & LY $\alpha_k$ & LY $\|\alpha_k\Delta x_k\|$ &
$k$ & $\|F_k\|$ & $\alpha_k$ & $\|\alpha_k\Delta x_k\|$ & $\|F_{k+1}\|/\|\Delta x_k\|^2$ \\
\midrule
$0$ & $4.19\times 10^{-3}$ & $4.96\times 10^{-3}$ & $0.409$ & $6.56\times 10^{-3}$ & $7$  & $3.49\times 10^{-5}$ & $0.851$ & $9.21\times 10^{-2}$ & (damped) \\
$1$ & $1.72\times 10^{-4}$ & $2.94\times 10^{-3}$ & $0.769$ & $6.68\times 10^{-3}$ & $8$  & $1.82\times 10^{-3}$ & $1.000$ & $7.82\times 10^{-2}$ & $0.220$ \\
$2$ & $8.99\times 10^{-9}$ & $6.87\times 10^{-4}$ & $1.000$ & $1.83\times 10^{-3}$ & $9$  & $1.35\times 10^{-3}$ & $1.000$ & $5.55\times 10^{-2}$ & $0.222$ \\
$3$ & $1.24\times 10^{-14}$ & $2.27\times 10^{-6}$ & $1.000$ & $4.43\times 10^{-5}$ & $10$ & $6.84\times 10^{-4}$ & $1.000$ & $4.35\times 10^{-2}$ & $0.235$ \\
$4$ & ---                   & $3.76\times 10^{-10}$ & $1.000$ & $1.27\times 10^{-9}$ & $11$ & $4.44\times 10^{-4}$ & $1.000$ & $1.11\times 10^{-2}$ & $0.254$ \\
$5$ & ---                   & $1.05\times 10^{-14}$ & ---     & ---                  & $12$ & $3.12\times 10^{-5}$ & $1.000$ & $7.62\times 10^{-3}$ & $0.240$ \\
    &                       &                       &         &                      & $13$ & $1.39\times 10^{-5}$ & $1.000$ & $1.60\times 10^{-4}$ & $0.271$ \\
    &                       &                       &         &                      & $14$ & $6.97\times 10^{-9}$ & $1.000$ & $7.07\times 10^{-6}$ & $0.239$ \\
    &                       &                       &         &                      & $15$ & $1.20\times 10^{-11}$ & $1.000$ & $2.45\times 10^{-10}$ & (num.\ floor) \\
    &                       &                       &         &                      & $16$ & $7.68\times 10^{-14}$ & ---     & ---                   & --- \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Cold-start stress test (\texorpdfstring{$24$}{24} model--seed trials)}

Table~\ref{tab:stress} stress-tests Algorithm~\ref{alg:handover} across $24$
model--seed trials ($4$ fixed seeds $\{1000,1037,1074,1111\}$ across all $6$
regimes, $\chi=6$), comparing pure CTMRG ($350$-step budget), naive early
undamped Newton handed over after $3$ CTMRG steps (distinguishing explosive
divergence $\|F\|>20$, numerical breakdown, and budget exhaustion), and
Algorithm~\ref{alg:handover} ($M_{\mathrm{CTM}}=600$ plus up to $5$ recovery
bursts of $30$ CTMRG steps). Note that the reported ``Warm-up'' and ``Rej.''
columns include CTMRG recovery bursts (for example, isotropic seed~$1074$ uses
$45$ initial CTMRG steps plus one $30$-step recovery burst with symmetry
projection defect $7.4\times 10^{-3}$, totaling $75$ CTMRG steps).

\begin{table}[t]
\centering
\caption{Cold-start stress test across $24$ model--seed trials ($4$ seeds
$\times$ $6$ regimes, $\chi=6$, target residual $10^{-12}$, synchronized to the
same receipt as Tables~\ref{tab:precond}--\ref{tab:quad}). Pure CTMRG uses a
$350$-step budget; Naive Early Newton hands over undamped after $3$ CTMRG steps
($10$-step budget, strictly enforced $80$-outer-operator-application FGMRES cap;
failure breakdown: diverged/breakdown/budget); Auto-Handover is
Algorithm~\ref{alg:handover} ($M_{\mathrm{CTM}}=600$ plus up to $5\times 30$
recovery steps; warm-up and rejection columns include recovery operations).}
\label{tab:stress}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Regime ($\chi=6$) & CTMRG & Naive (d/b/e) & Auto-Handover & Warm-up & Newt.\ & Rej.\ & Time (s) \\
\midrule
Iso.\ Crit.\ Ising ($C_{4v}$)       & $0/4$ & $0/4$ ($4/0/0$) & $\mathbf{4/4}$ & $187.5$ & $10.5$ & $28$ & $0.549$ \\
Aniso.\ $4{:}1$ Ising ($C_{2v}$)    & $0/4$ & $0/4$ ($4/0/0$) & $\mathbf{4/4}$ & $50.0$  & $13.8$ & $3$  & $0.325$ \\
Aniso.\ $10{:}1$ Ising ($C_{2v}$)   & $0/4$ & $0/4$ ($4/0/0$) & $\mathbf{4/4}$ & $65.0$  & $10.2$ & $0$  & $0.300$ \\
Aniso.\ Six-Vertex (Signed-$C_{2v}$)& $0/4$ & $0/4$ ($1/0/3$) & $\mathbf{4/4}$ & $22.5$  & $10.2$ & $2$  & $0.402$ \\
Complex Fisher (Non-Herm.)          & $4/4$ & $0/4$ ($4/0/0$) & $\mathbf{4/4}$ & $28.8$  & $3.0$  & $0$  & $0.093$ \\
Lee--Yang $0.050\ii$ (Non-Herm.)    & $4/4$ & $0/4$ ($4/0/0$) & $\mathbf{4/4}$ & $31.2$  & $3.2$  & $0$  & $0.108$ \\
\midrule
\textbf{Total ($24$ trials)}        & $\mathbf{8/24}$ & $\mathbf{0/24}$ ($21/0/3$) & $\mathbf{24/24}$ ($\mathbf{0}$ fail) & --- & --- & $33$ & --- \\
\bottomrule
\end{tabular}
\end{table}

Naive early Newton fails on all $24/24$ trials ($21$ explosive divergences and
$3$ budget exhaustions; giving it the same $32$-step Newton budget still yields
$0/24$). Under the strictly enforced $80$-outer-operator-application FGMRES
budget, $72/91$ linear solves in the $10$-step naive control reached the cap
without
converging (reflecting severe ill-conditioning far outside the Newton basin);
replacing approximate Krylov solves with exact dense direct Newton solves on
the same $24$ trials still yields $0/24$ convergence ($21$ diverged, $1$
breakdown, $2$ budget exhausted).
Algorithm~\ref{alg:handover} converges to $\|F\|_F<10^{-12}$ on $24/24$ trials
($0$ failures, $0/236$ linear non-convergences) with zero per-model tuning, recording $28$ rejections on
difficult isotropic critical seeds ($27$ premature trial rejections plus $1$
recovery burst) before handing over cleanly. We note two honest caveats: (i)~as emphasized in
Remark~\ref{rem:proxy}, this demonstrates strong empirical robustness on the
tested regimes rather than a universal global guarantee; and (ii)~convergence
means satisfying the pulling-through residual criterion $\|F\|_F<10^{-12}$, and
different cold-start seeds in critical or degenerate regimes can converge to
distinct local finite-$\chi$ fixed points with slightly different free energies
rather than a unique global physical root.

\section{Discussion and Outlook}\label{sec:discussion}

We have extended the Newton pulling-through framework of Burgelman et
al.~\cite{burgelman2026} beyond real $C_{4v}$-symmetric tensors to general
(signed-)$C_{2v}$ and complex-Boltzmann-weight non-Hermitian 2D tensor
networks, paired with a rigorous local two-scale convergence analysis and an
effective zero-tuning automatic hand-over algorithm.

Three explicit scope boundaries highlight natural directions for future work:
\begin{enumerate}
  \item \emph{Completely asymmetric ($C_1$) networks:} Our unified formulation
  exploits signed horizontal and vertical reflection symmetry to parameterize
  the boundary by $(A_{L,v},A_{L,h},C,\lambda)$. Completely general chiral or
  $C_1$ networks require four corners $(C_1,C_2,C_3,C_4)$ and four edge tensors
  with biorthogonal projectors; extending the horizontal-slice transversality
  proof of Theorem~\ref{thm:manifold}(2) to four-corner biorthogonal Stiefel
  manifolds is a natural next step.
  \item \emph{Near-singular complex transfer operators:} Over $\C$, complex
  non-normality permits resolvent amplification $\alpha_{\mathrm{nn}}>1$, and
  if two eigenvalues coalesce near eigenvalue~$1$ into a Jordan block (or a
  competing peripheral eigenvalue approaches $1$, e.g., at a Fisher-zero band
  or Lee--Yang edge singularity), $\|R_{s,\alpha}^{(T)}\|_{F\to F}\to\infty$,
  so the \emph{sufficient} Kantorovich initial-step threshold
  $\beta_0<1/(2\bar{\omega})$ obtained from Theorem~\ref{thm:kantorovich}'s
  upper bound $\omega_{\min}\le\bar{\omega}$ shrinks accordingly (without
  implying that the optimal constant $\omega_{\min}$ itself must diverge along
  decoupled directions; for any fixed $\beta_0>0$, the certified ball radius
  $r_-=2\beta_0/(1+\sqrt{1-2\omega\beta_0})$ grows with $\omega$ until the
  sufficient condition $h_0<1/2$ is lost).
  \item \emph{Large-$\chi$ matrix-free scaling:} Each matrix-free Jacobian
  application costs $O(\chi^3 d^2+\chi^2 d^4)$ operations. At large bond
  dimensions ($\chi\ge 32$), replacing dense shifted LU ($O(\chi^6)$ setup)
  with outer FGMRES + matrix-free deflated inner GMRES (using shift-and-invert
  around $1$ for exact closest-to-$1$ deflation), combined with implicit
  complement application and low-rank truncated Sylvester solves on the leading
  $m\ll(d-1)\chi$ modes of $K$, keeps per-operator complexity at
  $O(\chi^3 d^2)$ while bounding memory (modulo Krylov iteration counts and
  deflation setup).
\end{enumerate}

\medskip
\noindent\textbf{Reproducibility.}
All numerical tables, Jacobian finite-difference checks, matched-start Armijo
and Lee--Yang checks, and the $24$-trial ($\chi=6$) cold-start stress test are
reproduced deterministically by
\nolinkurl{analysis/1920_non_c4v_newton_pulling_through.py} (fast subset via
\texttt{--quick}; full run logs Python/NumPy/SciPy/BLAS and thread environment
metadata). Independent unit and adversarial edge-case verification---covering
polar-retracted Jacobians, real/complex/rescaled six-vertex rotated tori,
near-$\Delta=-1$ Bethe-ansatz continuity, defective-corner Schur Sylvester and
recovery guards, vanishing complex fourth-root guards, FGMRES convergence
flags, Euclidean vs.\ bilinear complex corner conditioning, and $8$ fast
cold-start trials at $\chi=4$---is provided by the $16$-test suite
\nolinkurl{tests/test_1920_non_c4v_newton_pulling_through.py}.

\end{document}